\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}
  \definecolor{publink}{rgb}{0.10,0.20,0.55}
  \definecolor{pubcite}{rgb}{0.00,0.40,0.20}
  \hypersetup{colorlinks=true,linkcolor=publink,urlcolor=publink,citecolor=pubcite,linktoc=page}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}

\usepackage{tikz}
\usepackage[section]{placeins}
\usepackage{needspace}
\usetikzlibrary{arrows.meta,positioning,calc,patterns}

\title{The Alon--Tarsi conjecture at orders $2p$}
\author{Nils Juenemann}
\date{December 6, 2026}
\hypersetup{pdftitle={The Alon-Tarsi conjecture at orders 2p},pdfauthor={Nils Juenemann}}

\begin{document}
\maketitle

\begin{abstract}
Let $D_n = [\prod_{i,j=1}^n x_{ij}] \det(X)^n$. For every prime $p \ge 5$ I prove
\[
  D_{2p} \equiv 5\, p^6\, W_p \pmod{p^7}, \qquad W_p = \frac{\binom{2p}p - 2}{p^3}.
\]
Thus the Alon--Tarsi conjecture holds at order $2p$ for every prime $p \ge 7$ that is not a Wolstenholme prime; this settles the previously open
orders $122$, $302$ and $326$. The proof expresses $D_{2p}$ as a trace built from an integral boundary operator and its Hodge conjugate.
Modulo $p^3$, the trace of a word in these two operators depends only on its length. Pure traces are evaluated through circuit
partitions and Bernoulli congruences; a congruence on circulant matrices and an orbit count extend the evaluation to
mixed words.
\end{abstract}

\section{Introduction}\label{sec:introduction}

\subsection{Background}\label{subsec:background}

The sign of a Latin square is the product of the signs of its rows and columns read as permutations, and the Alon--Tarsi
conjecture \cite{AT} states that for even $n$ the numbers $L_n^e$ and $L_n^o$ of Latin squares of order $n$ with sign $+1$ and $-1$ differ. With
\[
  D_n = [x_{11} x_{12} \cdots x_{nn}] \det(X)^n
\]
one has $L_n^e - L_n^o = (-1)^{\binom n2} D_n$ by Janssen's identity \cite[Theorem~3.2]{Janssen} (see \cite[(1.2)]{SW12}), and the conjecture is $D_n \ne 0$ for even $n$.
The two numbers agree to leading order, $|L_n^e - L_n^o| \le (L_n^e + L_n^o)^{1/2 + o(1)}$ \cite{Alpoge}, and so do the finer parity classes
\cite{CavenaghWanless}; the conjecture concerns a comparatively tiny difference, and the nonvanishing criteria discussed below, including the present one, are arithmetic.
It is known for $n = p \pm 1$ with $p$ an odd prime \cite[Theorem~3.2]{Glynn}, \cite[Theorem~9]{Drisko97}, for $n = p + 3$ and $n = p + 5$ for large ranges of
primes \cite{AT26}, and for ten orders $n = p + 7$ \cite{PartII}.

\subsection{Results}\label{subsec:results}

Here $v_p(x)$ is the exponent of the largest power of a prime $p$ dividing an integer $x$, with $v_p(0) = \infty$.
For a prime $p$ let $W_p = (\binom{2p}{p} - 2)/p^3$; by Wolstenholme's theorem $W_p$ is an integer for $p \ge 5$, and by Glaisher's
congruence $\binom{2p-1}{p-1} \equiv 1 - \frac23 p^3 B_{p-3} \pmod{p^4}$ (see \cite[(1.2)]{BHMT}),
\begin{equation}\label{eq:glaisher}
  W_p \equiv -\frac43 B_{p-3} \pmod p .
\end{equation}
A Wolstenholme prime is a prime $p$ with $p \mid W_p$; the known ones are $16843$ and $2124679$, and Booker, Hathi, Mossinghoff and
Trudgian \cite{BHMT} showed that there are no others below $10^{11}$.

\begin{theorem}\label{thm:main}
For every prime $p \ge 5$,
\[
  D_{2p} \equiv 5\, p^6\, W_p \pmod{p^7}.
\]
In particular $p^6 \mid D_{2p}$. If $p \ge 7$ and $p \nmid W_p$, then $v_p(D_{2p}) = 6$, and the Alon--Tarsi conjecture holds at order $2p$.
\end{theorem}

\begin{corollary}\label{cor:orders}
The Alon--Tarsi conjecture holds at every order $n = 2p$ with $p$ prime and $7 \le p < 10^{11}$, $p \notin \{16843, 2124679\}$; in particular at
$122 = 2 \cdot 61$, $302 = 2 \cdot 151$ and $326 = 2 \cdot 163$, where $5 W_p \bmod p$ is $11$, $109$ and $136$. Together with \cite{AT26} and \cite{PartII}, the conjecture
holds for all even $n \le 122$, and the even orders up to $400$ that remain open are $124$, $208$, $220$, $304$ and $328$.
\end{corollary}

By a recent preprint of Bachmann \cite[Main Theorem]{Bachmann}, infinitely many primes are not Wolstenholme primes; with
Theorem~\ref{thm:main} the Alon--Tarsi conjecture therefore holds at infinitely many orders $2p$.
By Huang and Rota \cite[Section~3]{HuangRota}, the Alon--Tarsi conjecture at an even order $n$ implies Rota's basis conjecture for
$n$-dimensional vector spaces over fields of characteristic zero, so Corollary~\ref{cor:orders} gives these cases of Rota's conjecture as well.

The proofs of Theorem~\ref{thm:main}, of the orders $122$, $302$ and $326$ and of Corollary~\ref{cor:dual} below are formalised in Lean and checked by
the Lean kernel (Section~\ref{sec:lean}).

The orders $n = 2p$ have a history of their own: the title of a paper of Drisko \cite{Drisko98} claims the conjecture for all orders $2^r p$,
but, as Stones and Wanless explain \cite[p.~7]{SW12}, the passage from the prime $p$ to the even orders relies on a result of Zappa
\cite[Proposition~3]{Zappa} that Glynn found to be unreliable \cite{Glynn}, while Drisko's proof of the extended conjecture at odd prime orders
\cite[Theorem~4]{Drisko98} remains valid. The proof of Theorem~\ref{thm:main} uses no doubling step; it works directly at order $2p$, and for $r = 1$
and $p \ge 7$ it recovers the claim of \cite{Drisko98} whenever $p$ is not a Wolstenholme prime.

Table~\ref{tab:residues} compares the $p$-adic residues used for even orders; its first two rows are the theorems of Glynn
\cite[Theorem~3.2]{Glynn} and Drisko \cite[Theorem~9]{Drisko97}, rewritten with Janssen's identity. Drisko's proof counts Latin squares in orbits of a group of isotopisms, and Stones and Wanless showed that
congruences modulo $t^3$ do not reach other orders: for $t \le n$ the difference $L^e_{n+1} - L^o_{n+1}$ is divisible by $t^3$ unless $t = n$ is an
odd prime \cite[Corollary~3.7 and Section~5]{SW12}. In particular $p^3 \mid D_{p+m}$ for odd $3 \le m < p$, and the criteria for the orders $p + 3$,
$p + 5$ and $p + 7$ use the residue $D_{p+m}/p^3 \bmod p$, a weighted sum of factorials \cite{AT26, PartI}. For $n = 2p$ the power of $p$ is
larger, and Theorem~\ref{thm:main} evaluates the residue $D_{2p}/p^6 \bmod p$. The proof also counts orbits of $p$-groups (Lemma~\ref{lem:orbit-sums}), but
the groups act on cycle decompositions of directed graphs and on tuples of $(0,1)$-matrices, not on Latin squares.

\begin{table}[ht]
\centering
\small
\begin{tabular}{lccl}
\toprule
order $n$ & divisor & residue modulo $p$ & source\\
\midrule
$p - 1$ & $1$ & $D_n \equiv 1$ & \cite{Glynn}\\
$p + 1$ & $p^2$ & $D_n/p^2 \equiv 1$ & \cite{Drisko97}\\
$p + m$, $m$ odd, $3 \le m < p$ & $p^3$ & $D_n/p^3$, sum of factorials & \cite{AT26, PartI}\\
$2p$, $p \ge 5$ & $p^6$ & $D_n/p^6 \equiv 5 W_p$ & Theorem~\ref{thm:main}\\
\bottomrule
\end{tabular}
\caption{$p$-adic divisibility and nonvanishing criteria for the known families of even orders. Here $p$ is an odd prime, the divisor is a
power of $p$ that divides $D_n$, and a nonzero residue of $D_n$ divided by it proves $D_n \ne 0$.}
\label{tab:residues}
\end{table}

\subsection{Idea and roadmap}\label{subsec:roadmap}

The proof has three steps. Splitting a Latin square of order $2p$ into four $p \times p$ quadrants gives an exact trace formula
\[
  D_{2p} = -(p!)^4 \operatorname{Tr}_E\bigl((TN)^2\bigr)
\]
on $E = \Lambda^p(\Lambda^p \Z^{2p})$, where $N$ is an integral boundary operator and $T$ its Hodge conjugate, and $\dim E \equiv p^2 W_p \pmod{p^3}$
(Section~\ref{sec:digit}). Next, counting circuit partitions of directed cycles of blocks under rotations of the blocks determines the traces of
all powers of $N$ modulo $p^3$ (Section~\ref{sec:pure-traces}). Finally, a polynomial congruence on circulant matrices implies
\[
  \operatorname{Tr}_E\bigl((N - T)\, w(N, T)\bigr) \equiv 0 \pmod{p^3}
\]
for every word $w$ (Section~\ref{sec:word-equality}). Thus the mixed trace $\operatorname{Tr}_E(TNTN)$ can be replaced by $\operatorname{Tr}_E(N^4)$, which gives
Theorem~\ref{thm:main} (Section~\ref{sec:proof-main}). Figure~\ref{fig:proofmap} shows how the parts depend on each other, and
Section~\ref{sec:rem} interprets the trace identities and discusses the Wolstenholme primes.

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[
  font=\footnotesize,
  box/.style={draw=black!60, rounded corners=2pt, align=center, text width=3.1cm, minimum height=1.0cm, inner sep=3pt, fill=blue!6},
  main/.style={box, fill=orange!15},
  arr/.style={-{Stealth[length=2.2mm]}, thick, black!65}]
  \node[main] (thm) at (5.8,0) {Theorem~\ref{thm:main}\\ $D_{2p}/p^6 \equiv 5 W_p$};
  \node[box] (trace) at (0,-1.9) {trace formula \eqref{eq:digit-trace}\\ Prop.~\ref{prop:four-quadrant}, Lemma~\ref{lem:compression}};
  \node[box] (fock) at (0,-3.6) {exterior algebra\\ model, Lemma~\ref{lem:fock}};
  \node[box] (dim) at (3.8,-1.9) {$\dim E \equiv p^2 W_p$\\ Lemma~\ref{lem:dimension}};
  \node[box] (pure) at (7.6,-1.9) {pure traces\\ Theorem~\ref{thm:pure}};
  \node[box] (word) at (11.8,-1.9) {mixed words\\ Theorem~\ref{thm:word-equality}};
  \node[box] (rec) at (7.6,-3.6) {recursion in $m$\\ Prop.~\ref{prop:pure-recursion}};
  \node[box] (single) at (7.6,-5.2) {single trace\\ Prop.~\ref{prop:single-trace}, Lemma~\ref{lem:table-sum}};
  \node[box] (source) at (11.8,-3.6) {source content\\ Prop.~\ref{prop:source-content}};
  \node[box] (orbit) at (11.8,-5.2) {word sources, orbits\\ Lemma~\ref{lem:word-source-content}, Prop.~\ref{prop:orbit-count}};
  \foreach \b in {trace, dim, pure, word} \draw[arr] (\b.north) -- (thm.south);
  \draw[arr] (rec.north) -- (pure.south);
  \draw[arr] (single.east) -- (9.75,-5.2) |- (pure.east);
  \draw[arr] (source.north) -- (word.south);
  \draw[arr] (orbit.east) -- (13.95,-5.2) |- (word.east);
  \draw[arr] (fock.east) -- (5.6,-3.6) |- (rec.west);
  \draw[arr] (fock.south) -- (0,-6.3) -| (orbit.south);
\end{tikzpicture}}
\caption{The structure of the proof of Theorem~\ref{thm:main}.}
\label{fig:proofmap}
\end{figure}
\section{A trace formula for \texorpdfstring{$D_{2p}$}{D\_2p}}\label{sec:digit}

\subsection{The boundary operator}\label{subsec:boundary-operator}

Let $r \ge 1$, $n = 2r$ and $V = \Z^n$ with basis $e_1, \dots, e_n$. Let $\mathcal S$ be the set of $r$-subsets of $[n] = \{1, \dots, n\}$; for
$S \in \mathcal S$ write $e_S = e_{s_1} \wedge \dots \wedge e_{s_r}$ with $s_1 < \dots < s_r$. For a word $w$ of distinct letters let $\operatorname{sort}(w) \in \{\pm 1\}$ be
the sign of the permutation that sorts it, and for $S \in \mathcal S$ let $\varepsilon(S) = \operatorname{sort}(s_1, \dots, s_r, t_1, \dots, t_r)$, where
$S^c = \{t_1 < \dots < t_r\}$. Then $\varepsilon(S)\, \varepsilon(S^c) = (-1)^{r^2} = (-1)^r$.

The space $W = (\Lambda^r V)^{\otimes r}$ has the basis $e_I = e_{I_1} \otimes \dots \otimes e_{I_r}$, $I = (I_1, \dots, I_r) \in \mathcal S^r$. Put $I^c = (I_1^c, \dots, I_r^c)$,
$\varepsilon(I) = \prod_i \varepsilon(I_i)$ and
\[
  H e_I = \varepsilon(I)\, e_{I^c}.
\]
Then $\varepsilon(I^c) = (-1)^r \varepsilon(I)$, so $H^2 = (-1)^r$ and $H^{\mathsf T} = (-1)^r H$. For $I, J \in \mathcal S^r$ let $\mathcal A(I, J)$ be the set of $r \times r$
arrays with entries in $[n]$ whose $i$-th row consists of the elements of $I_i$ and whose $j$-th column consists of the elements of
$J_j$, and put
\[
  Q_{J, I} = \sum_{a \in \mathcal A(I, J)} \prod_{i=1}^r \operatorname{sort}(a_{i1}, \dots, a_{ir}) \prod_{j=1}^r \operatorname{sort}(a_{1j}, \dots, a_{rj}).
\]
Transposing the arrays shows $Q_{J,I} = Q_{I,J}$. I call $Q$ the \emph{boundary operator}: it passes from the row sets of an $r \times r$
quadrant of a Latin square to its column sets, and $H$ passes from a quadrant to its neighbour, where every row or column carries the
complementary set. Finally $Q^H = H Q H^{-1}$, the Hodge conjugate of $Q$; it is again an integral symmetric matrix.

Figure~\ref{fig:quadrants} shows how the four quadrants of a Latin square are linked by $Q$ and $H$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  qarr/.style={-{Stealth[length=2mm]}, thick, blue!60!black},
  harr/.style={-{Stealth[length=2mm]}, thick, red!60!black, dashed},
  lab/.style={inner sep=1.5pt}]
  \fill[blue!6] (0,2) rectangle (2,4); \fill[orange!12] (2,2) rectangle (4,4);
  \fill[green!8] (0,0) rectangle (2,2); \fill[red!7] (2,0) rectangle (4,2);
  \draw[thick] (0,0) rectangle (4,4); \draw[thick] (2,0) -- (2,4); \draw[thick] (0,2) -- (4,2);
  \node[lab] (I)  at (1,4.45) {$I$};    \node[lab] (J)  at (3,4.45) {$J$};
  \node[lab] (Ic) at (1,-0.45) {$I^c$}; \node[lab] (Jc) at (3,-0.45) {$J^c$};
  \node[lab] (S)  at (-0.5,3) {$S$};    \node[lab] (Sc) at (4.55,3) {$S^c$};
  \node[lab] (Rc) at (-0.55,1) {$R^c$}; \node[lab] (R)  at (4.5,1) {$R$};
  \draw[qarr] (I.west) to[bend right=40] node[above left, pos=0.4] {$Q$} (S.north);
  \draw[qarr] (Sc.north) to[bend right=40] node[above right, pos=0.6] {$Q$} (J.east);
  \draw[qarr] (Jc.east) to[bend right=40] node[below right, pos=0.4] {$Q$} (R.south);
  \draw[qarr] (Rc.south) to[bend right=40] node[below left, pos=0.6] {$Q$} (Ic.west);
  \draw[harr] (S.east) -- node[fill=white, inner sep=1pt, pos=0.5] {$H$} (Sc.west);
  \draw[harr] (J.south) -- node[fill=white, inner sep=1pt, pos=0.5] {$H$} (Jc.north);
  \draw[harr] (R.west) -- node[fill=white, inner sep=1pt, pos=0.5] {$H$} (Rc.east);
  \draw[harr] (Ic.north) -- node[fill=white, inner sep=1pt, pos=0.5] {$H$} (I.south);
  \begin{scope}[shift={(7,0.4)}, x=0.8cm, y=0.8cm]
    \fill[blue!6] (0,2) rectangle (2,4); \fill[orange!12] (2,2) rectangle (4,4);
    \fill[green!8] (0,0) rectangle (2,2); \fill[red!7] (2,0) rectangle (4,2);
    \draw[step=1, black!40] (0,0) grid (4,4);
    \draw[thick] (0,0) rectangle (4,4); \draw[thick] (2,0) -- (2,4); \draw[thick] (0,2) -- (4,2);
    \foreach \r/\row in {0/{1,2,3,4}, 1/{2,1,4,3}, 2/{3,4,1,2}, 3/{4,3,2,1}}
      \foreach \v [count=\c from 0] in \row
        \node at (\c + 0.5, 3.5 - \r) {$\v$};
    \node[left, font=\scriptsize] at (0,3.5) {$\{1,2\}$}; \node[left, font=\scriptsize] at (0,2.5) {$\{1,2\}$};
    \node[above, font=\scriptsize, rotate=90, anchor=west] at (0.5,4.05) {$\{1,2\}$}; \node[above, font=\scriptsize, rotate=90, anchor=west] at (1.5,4.05) {$\{1,2\}$};
  \end{scope}
\end{tikzpicture}
\caption{Left: a Latin square of order $2r$ split into four $r \times r$ quadrants. Each quadrant has a family of row sets and a family of
column sets ($S$, $I$ for the upper left one); $Q$ passes from the column sets of a quadrant to its row sets, and $H$ passes to the
complementary sets in the neighbouring quadrant. Going once around gives $(QH)^4$. Right: a Latin square of order $4$; its upper left
quadrant has the row sets $S = (\{1,2\}, \{1,2\})$ and the column sets $I = (\{1,2\}, \{1,2\})$.}
\label{fig:quadrants}
\end{figure}
\FloatBarrier

\begin{proposition}\label{prop:four-quadrant}
For $n = 2r$,
\[
  (-1)^r D_n = \operatorname{Tr}_W\bigl((HQ)^4\bigr) = \operatorname{Tr}_W\bigl((Q^H Q)^2\bigr).
\]
\end{proposition}

\begin{proof}
For $I, J \in \mathcal S^r$ let $A(I, J)$ be the sum, over the $r \times n$ arrays whose rows are permutations of $[n]$, whose first $r$
columns have the entry sets $I_1, \dots, I_r$ and whose last $r$ columns have the entry sets $J_1, \dots, J_r$, of the product of the signs
of the rows (as permutations) and of the signs $\operatorname{sort}$ of the columns, and put $B_{J,I} = A(I, J)$.

Split such an array into its left and right $r \times r$ halves. If the $i$-th row has the set $S_i$ on the left, it has $S_i^c$ on the
right, and its sign is $\operatorname{sort}(\text{left part})\, \operatorname{sort}(\text{right part})\, \varepsilon(S_i)$. Summing over $S = (S_1, \dots, S_r)$ gives
$A(I, J) = \sum_S Q_{J, S^c}\, \varepsilon(S)\, Q_{S, I}$, that is,
\[
  B = Q H Q .
\]
In the same way a Latin square of order $n$ is a pair of an upper and a lower $r \times n$ array of the kind above, with column sets
$K = (I, J)$ above and $K^c$ below, and the sign of the $k$-th column is the product of the two $\operatorname{sort}$ signs and $\varepsilon(K_k)$.
Hence the sum of the products of the row and column signs over all Latin squares is $\sum_{I, J} \varepsilon(I)\, \varepsilon(J)\, A(I, J)\, A(I^c, J^c)$.
For a Latin square of even order the product of its row, column and symbol signs is $(-1)^{n(n-1)/2} = (-1)^r$
\cite[Theorem~3.2]{Janssen}, and $D_n$ is the sum of the symbol signs. Since $\varepsilon(I^c) \varepsilon(J^c) = \varepsilon(I) \varepsilon(J)$,
\[
  (-1)^r D_n = \sum_{I, J} B_{J, I}\, \bigl(H B H^{\mathsf T}\bigr)_{J, I} = \operatorname{Tr}\bigl(B^{\mathsf T} H B H^{\mathsf T}\bigr).
\]
With $B^{\mathsf T} = Q H^{\mathsf T} Q = (-1)^r Q H Q$ and $H^{\mathsf T} = (-1)^r H$ this is $\operatorname{Tr}((QH)^4) = \operatorname{Tr}((HQ)^4)$. Finally
$Q^H Q = H Q H^{-1} Q = (-1)^r (HQ)^2$.
\end{proof}

A related trace formula for even $n$, summed over Schur modules, is \cite[Theorem~3.8]{AT1116}; the congruences below need the
single integral trace of Proposition~\ref{prop:four-quadrant}.

As a check, I computed $\operatorname{Tr}_W((Q^H Q)^2)$ by computer for $n = 2, 4, 6$. The values are $2$, $576$ and $199065600$, in accordance with
$(-1)^r D_n$: exchanging rows and symbols shows that $D_n$ is also the sum of the row signs, so $D_n = n!\,(n-1)!\,(R_n^{re} - R_n^{ro})$, and
\cite[Table~3]{SW12} gives $R_n^{re} - R_n^{ro} = -1, 4, -2304$ for these $n$.

\subsection{Compression for odd \texorpdfstring{$r$}{r}}\label{subsec:compression}

Let $P_\sigma$ permute the tensor factors of $W$. Exchanging two rows of an array in $\mathcal A(I, J)$ negates all $r$ column signs, and
exchanging two columns negates all row signs; hence $Q P_\sigma = \operatorname{sgn}(\sigma)^r Q = P_\sigma Q$, and $H$ commutes with $P_\sigma$.

\begin{lemma}\label{lem:compression}
Let $r$ be odd and $E = \Lambda^r(\Lambda^r V)$, with the basis $e_{S_1} \wedge \dots \wedge e_{S_r}$ indexed by $r$-element sets $\{S_1, \dots, S_r\}$ of
$r$-subsets. Let $\pi\colon W \to E$, $e_I \mapsto e_{I_1} \wedge \dots \wedge e_{I_r}$. Then $Q$ and $H$ induce operators $\overline Q$, $\overline H$ on $E$ with $\pi Q = \overline Q \pi$ and
$\pi H = \overline H \pi$; every word of positive length in $Q$ and $Q^H$ has the same trace on $W$ as the corresponding word in $\overline Q$ and
$\overline Q^H = \overline H\, \overline Q\, \overline H^{-1}$ on $E$; and every entry of $\overline Q$ is divisible by $r!$.
\end{lemma}

\begin{proof}
Over $\mathbb Q$, $\ker \pi$ is spanned by the vectors $(P_\sigma - \operatorname{sgn}\sigma)\, e_I$, and $W = W^- \oplus \ker \pi$ with
$W^- = \{w : P_\sigma w = \operatorname{sgn}(\sigma) w \text{ for all } \sigma\}$, on which $\pi$ is injective. For odd $r$ the relations above read
$Q P_\sigma = P_\sigma Q = \operatorname{sgn}(\sigma)\, Q$, so $Q$ annihilates $\ker \pi$ and maps $W$ into $W^-$; since $H$ commutes with every $P_\sigma$, the same
holds for $Q^H$, and $H$ preserves $\ker \pi$. Hence every word of positive length in $Q$ and $Q^H$ annihilates $\ker \pi$, maps into $W^-$,
and has the trace of the induced map on $W/\ker \pi \cong E$. For the integrality, $\overline Q\, \pi(e_I) = \sum_J Q_{J, I}\, \pi(e_J)$; the $r!$
orderings of a family $J$ with distinct members give the same contribution, because $Q_{P_\sigma J, I} = \operatorname{sgn}(\sigma) Q_{J,I}$ and
$\pi(e_{P_\sigma J}) = \operatorname{sgn}(\sigma)\, \pi(e_J)$, and families with a repeated member have $\pi(e_J) = 0$. Hence every entry of $\overline Q$ is $r!$ times an
entry of $Q$, up to sign.
\end{proof}

From now on $r = p$ is an odd prime, $E = \Lambda^p(\Lambda^p \Z^{2p})$, $\gamma = (-1)^{\binom p2}$, and
\[
  N = \frac{\gamma}{p!}\, \overline Q, \qquad T = \overline H N \overline H^{-1}, \qquad M = T N .
\]
By Lemma~\ref{lem:compression}, $N$ and $T$ are integral. The sign $\gamma$ makes $N$ the operator $\Theta/p!$ of Section~\ref{subsec:fock}; it does not
matter for products of even length. Then $(\overline Q^H\, \overline Q)^2 = (p!)^4 M^2$, and Proposition~\ref{prop:four-quadrant} becomes
\begin{equation}\label{eq:digit-trace}
  D_{2p} = -(p!)^4 \operatorname{Tr}_E(M^2).
\end{equation}

\subsection{The dimension of \texorpdfstring{$E$}{E}}\label{subsec:dimension}

\begin{lemma}\label{lem:dimension}
For $p \ge 5$, $\dim E = \binom{\binom{2p}p}{p} \equiv p^2 W_p \pmod{p^3}$.
\end{lemma}

\begin{proof}
Put $c = \binom{2p}{p} = 2 + p^3 W_p$. In $\dim E = \binom cp = \prod_{i=0}^{p-1} (c - i)/p!$ only the factor $c - 2 = p^3 W_p$ is divisible by $p$,
so $\dim E = p^2 W_p \prod_{i \ne 2} (c - i)/(p-1)!$. Modulo $p$ the last quotient is $2 \cdot 1 \cdot \prod_{i=3}^{p-1} (2 - i)/(p-1)! = 2\,(p-3)!/(p-1)! = 1$,
since $(p-1)(p-2) \equiv 2$.
\end{proof}

\needspace{8\baselineskip}
\subsection{An exterior algebra model}\label{subsec:fock}

The traces of words in $N$ and $T$ are coefficients of determinants. To see this, realise both operators in an exterior algebra.
Let $\mathcal F = \Lambda^{p^2}(\Z^p \otimes \Z^{2p})$ and, for a $p \times p$ matrix $K$, $\rho(K) = \Lambda^{p^2}(K \otimes I_{2p})$; its entries are integral
polynomials of degree $p^2$ in the entries of $K$. Let $\star$ be the integral orthogonal Hodge star of $\mathcal F$ and $\sigma(A) = \star A \star^{-1}$.
For invertible $K$,
\begin{equation}\label{eq:particle-hole}
  \sigma(\rho(K)) = \det(K)^{2p}\, \rho(K^{-\mathsf T}),
\end{equation}
since for $g \in \mathrm{GL}(U)$, $\dim U = 2k$, and $\omega, \eta \in \Lambda^k U$ one has $\Lambda^k(g)\omega \wedge \Lambda^k(g)\eta = \det(g)\, \omega \wedge \eta$, that is
$\Lambda^k(g)^{\mathsf T} \star \Lambda^k(g) = \det(g) \star$ (the generalised Laplace expansion); here $g = K \otimes I_{2p}$ and $\det g = \det(K)^{2p}$. In particular $\sigma(\rho(P)) = \rho(P)$ for every
permutation matrix $P$. Let $\mathbf J$ be the $p \times p$ exponent matrix with all entries $1$,
\[
  \Theta = [Z^{\mathbf J}]\, \rho(Z).
\]
Left or right multiplication of $Z$ by a permutation matrix permutes the variables and fixes the monomial $Z^{\mathbf J}$, so
\begin{equation}\label{eq:permutation-invariance}
  \rho(P)\, \Theta = \Theta\, \rho(P) = \Theta, \qquad \rho(P)\, \sigma(\Theta) = \sigma(\Theta)\, \rho(P) = \sigma(\Theta)
\end{equation}
for every permutation matrix $P$, and $\Theta$ is symmetric since $\rho(Z)^{\mathsf T} = \rho(Z^{\mathsf T})$. The next lemma identifies $\Theta$ and its Hodge
conjugate with $Q$ and $Q^H$; afterwards all traces can be computed in $\mathcal F$, where determinants are available.

\begin{lemma}\label{lem:fock}
Let $f_{ia}$ ($i \in [p]$, $a \in [2p]$) be the standard basis of $\Z^p \otimes \Z^{2p}$, ordered by $i$ and then by $a$, and for $I \in \mathcal S^p$ let
$f_I = \bigwedge_{i=1}^p (f_{i, s_1} \wedge \dots \wedge f_{i, s_p})$ with $I_i = \{s_1 < \dots < s_p\}$. The map $e_I \mapsto f_I$ identifies $W$ with the span $\mathcal W$
of the $f_I$, $\Theta$ and $\sigma(\Theta)$ vanish on the orthogonal complement of $\mathcal W$ and map into $\mathcal W$, and on $\mathcal W$
\[
  \Theta = \gamma\, Q, \qquad \sigma(\Theta) = \gamma\, Q^H = \gamma\, H Q H^{-1}, \qquad \gamma = (-1)^{\binom p2}.
\]
Consequently, for every word $w$ of positive length $m$, $\operatorname{Tr}_{\mathcal F}\, w(\Theta, \sigma(\Theta)) = (p!)^m\, \operatorname{Tr}_E\, w(N, T)$.
\end{lemma}

\begin{proof}
$\rho(Z) f_{ia} = \sum_j Z_{ji} f_{ja}$. In $\rho(Z) f_A$ for a basis vector $f_A$ of degree $p^2$, the coefficient of $Z^{\mathbf J}$ uses every column of $Z$
exactly $p$ times, so $A$ contains $p$ vectors $f_{i\cdot}$ for every $i$, that is $f_A = \pm f_I$; and it uses every row exactly $p$ times, so the
result lies in $\mathcal W$. For $f_I$ the coefficient of $Z^{\mathbf J}$ distributes, for every $i$, the colours of $I_i$ bijectively to the rows $j$:
this is a $p \times p$ array with the colour set $I_i$ in column $i$, and its row sets $J_1, \dots, J_p$ give the target $f_J$. The sign is that of
the reordering of the $p^2$ cells from "by column, then by colour" to "by row, then by colour"; going through "by column, then by row"
and "by row, then by column", it is $\prod_i \operatorname{sort}(\text{column } i) \cdot (-1)^{\binom p2^2} \cdot \prod_j \operatorname{sort}(\text{row } j)$, since the
transposition of a $p \times p$ grid has $\binom p2^2$ inversions. Up to the transposition of the arrays, which does not change $Q$, this is
$\Theta f_I = \gamma \sum_J Q_{J,I} f_J$.

For the Hodge star, $\star f_A = \operatorname{sgn}(A, A^c)\, f_{A^c}$ in the orthonormal basis. For $A$ with row sets $I$, the word $(A, A^c)$ consists of the
blocks $I_1, \dots, I_p, I_1^c, \dots, I_p^c$ of size $p$ each; bringing $I_i^c$ next to $I_i$ for $i = 1, \dots, p$ moves a block of size $p$ past
$(p - i)$ blocks of size $p$, which has the sign $(-1)^{p^2 (p - i)}$, in total $(-1)^{p^2 \binom p2} = \gamma$, and then sorting within row $i$ gives
$\varepsilon(I_i)$. Hence $\star f_I = \gamma\, \varepsilon(I) f_{I^c}$, that is $\star|_{\mathcal W} = \gamma H$, and $\sigma(\Theta)|_{\mathcal W} = H (\gamma Q) H^{-1} = \gamma Q^H$. The trace
formula follows with Lemma~\ref{lem:compression}, since $\gamma\, \overline Q = p!\, N$ and $\gamma\, \overline Q^H = p!\, T$ on $E$ by the definition of $N$ and $T$.
\end{proof}
\section{Pure power traces}\label{sec:pure-traces}

\begin{theorem}\label{thm:pure}
For every prime $p \ge 5$ and every $m \ge 0$,
\[
  \operatorname{Tr}_E(N^m) \equiv \operatorname{Tr}_E(T^m) \equiv (-1)^m \Bigl(1 - \frac{3m}2\Bigr) \dim E \pmod{p^3}.
\]
\end{theorem}

$T$ is conjugate to $N$, so it suffices to treat $N$. Put $R_m = \operatorname{Tr}_E(N^m)$ and $d = \dim E$. The proof has two parts: a recursion
that expresses every $R_m$ through $R_1$ (Proposition~\ref{prop:pure-recursion}), and the value of the single trace $R_1$
(Proposition~\ref{prop:single-trace}), which rests on a table sum (Lemma~\ref{lem:table-sum}).

\subsection{Three counting lemmas}\label{subsec:orbit-sums}

The counts modulo powers of $p$ in this section and in Section~\ref{sec:word-equality} rest on three lemmas.

\begin{lemma}\label{lem:orbit-sums}
Let a finite abelian group $G$ act on a finite set $X$, and let $f$ be a $G$-invariant function on $X$ with values in a commutative ring
$R$. For $H \le G$ the set $X_H$ of points with stabiliser $H$ is a union of $G$-orbits, and the sum of $f$ over $X_H$ is $[G : H]$ times
the sum of $f$ over one point of each of these orbits. In particular, if $|G|$ is a power of $p$, the sum of $f$ over $X$ is congruent
modulo $pR$ to its sum over the fixed points of $G$.
\end{lemma}

\begin{proof}
Since $G$ is abelian, all points of an orbit have the same stabiliser $H$; the orbit has $[G : H]$ points, and $f$ is constant on it. If
$|G|$ is a power of $p$, every orbit of more than one point has length divisible by $p$.
\end{proof}

The pure traces and the source of Section~\ref{sec:word-equality} are values at $t = -2p$ of polynomials that count routings by their number of
cycles and vanish at $t = -p$. The second lemma reduces such a value to the routings with three cycles.

\begin{lemma}\label{lem:three-cycles}
Let $P(t) = \sum_{k \ge 1} c_k t^k$ with $c_k \in \Z_{(p)}$ and $P(-p) = 0$, and let $h \ge 1$ with $p\, c_1 \equiv 0$ and $p^k c_k \equiv 0 \pmod{p^h}$
for all $k \ge 4$. Then $P(-2p) \equiv -4 p^3 c_3 \pmod{p^h}$.
\end{lemma}

\begin{proof}
$P(-2p) = P(-2p) - 4 P(-p) = 2p\, c_1 + \sum_{k \ge 3} (-1)^k (2^k - 4)\, p^k c_k$, and modulo $p^h$ only the term $k = 3$ remains.
\end{proof}

The third lemma counts the partitions of $\mathbb F_p$ into three blocks by their block sums; it is used in
Propositions~\ref{prop:pure-recursion} and~\ref{prop:single-trace} and in Lemma~\ref{lem:inversion}.

\begin{lemma}\label{lem:affine-counts}
Let $k = (k_1, k_2, k_3)$ with $k_i \ge 1$ and $k_1 + k_2 + k_3 = p$, $B_k = k_1!\, k_2!\, k_3!$ and $n_k = p!/B_k$. For $s = (s_1, s_2) \in \mathbb F_p^2$
let $\mathcal P_k(s)$ be the number of ordered partitions $(S_1, S_2, S_3)$ of $\mathbb F_p$ with $|S_i| = k_i$ and block sums $s_1$, $s_2$ (and
$s_3 = -s_1 - s_2$). Then $\mathcal P_k$ takes a value $v_k$ on the line $\mathcal L_k = \mathbb F_p\, (k_1, k_2)$ and a value $u_k$ off it,
$n_k = p\, v_k + p(p-1)\, u_k$, and $B_k\, (v_k - u_k) \equiv -1 \pmod p$.
\end{lemma}

\begin{proof}
The affine maps $i \mapsto ai + b$, $a \ne 0$, permute these partitions and map the block sums $s$ to $as + b\, (k_1, k_2)$. This group of
order $p(p-1)$ acts transitively on $\mathcal L_k$ and on its complement, since $s$ and $(k_1, k_2)$ are linearly independent for $s \notin \mathcal L_k$.
Counting all partitions gives $n_k$, and $v_k - u_k \equiv n_k/p = (p-1)!/B_k \equiv -1/B_k$ by Wilson's theorem.
\end{proof}

\subsection{Cycle partitions}\label{subsec:cycle-partitions}

For $m \ge 1$ let $\Gamma_{p,m}$ be the directed graph with vertices $(i, x)$, $i \in \Z/m$, $x \in \mathbb F_p$, and all arcs $(i, x) \to (i+1, y)$; every
vertex has in- and out-degree $p$. A routing (a bijection from incoming to outgoing arcs at every vertex) splits the arcs into cycles;
let $J_{p,m}(t) = \sum_k a_{m,k} t^k$ count the routings by their number of cycles. These counts carry the pure traces, and the
rotations of the blocks act on them. The cycle expansion of the determinant \cite[(3.5)]{FoataZeilberger} gives
$J_{p,m}(t) = [X_0^{\mathbf J} \cdots X_{m-1}^{\mathbf J}] \det(I - X_0 \cdots X_{m-1})^{-t}$, and since $\operatorname{Tr}_{\mathcal F} \rho(Y) = [t^{p^2}] \det(I + tY)^{2p}$, the
extraction and Lemma~\ref{lem:fock} give
\begin{equation}\label{eq:R-from-J}
  R_m = \frac{\operatorname{Tr}_{\mathcal F} \Theta^m}{(p!)^m} = -\frac{J_{p,m}(-2p)}{(p!)^m},
\end{equation}
the sign coming from the odd degree $p^2$ in $X_0$.

\begin{proposition}\label{prop:pure-recursion}
For every prime $p \ge 5$ and $m \ge 0$, $R_m \equiv (-1)^m \bigl((1 - m)\, d - m R_1\bigr) \pmod{p^3}$.
\end{proposition}

The rotations of the blocks reduce the count modulo $p^{m+3}$ to the routings with three cycles, and among these only the routings
fixed by a line of rotations without zero coordinates contribute. These are described by voltages on a quotient digraph, their number is
computed from the affine counts of Lemma~\ref{lem:affine-counts}, and its dependence on $m$ turns out to be linear.

\begin{proof}
For $m = 0$ both sides equal $d$; assume $m \ge 1$.

\emph{Stabilisers.} The group $G = \mathbb F_p^m$ rotates the $p$ vertices of every block independently and acts on the routings, preserving
the number of cycles. Let $K \le G$ be the stabiliser of a routing $\Phi$. An element of $K$ that is zero on two adjacent blocks fixes every arc
between them. Since it commutes with $\Phi$, it then fixes every cycle through such an arc pointwise, and every cycle passes all blocks, so
the element is zero. Hence the projection of $K$ to two adjacent coordinates is injective and $\dim K \le 2$ ($\dim K \le 1$ for $m = 1$). If
$\Phi$ has fewer than $p$ cycles, the $p$-group $K$ fixes every cycle as a set and acts faithfully on it by rotations, so $\dim K \le 1$.
By Lemma~\ref{lem:orbit-sums} with $f = 1$, $v_p(a_{m,k}) \ge m - 1$ for $1 \le k < p$ and $v_p(a_{m,k}) \ge m - 2$ for all $k$.

\emph{Reduction to three cycles.} The Laplacian $pI - P_m \otimes \mathbf J_p$ has the eigenvalue $p$ on the vectors with zero sum on every block and is
$p(I - P_m)$ on the blockwise constant vectors. By the matrix-tree theorem \cite[Theorem~7]{BEST} every vertex is the root of $p^{mp-2}$ spanning
arborescences, and by the BEST theorem \cite[Theorem~6]{BEST} $a_{m,1} = p^{mp-2} ((p-1)!)^{mp}$. Moreover, $J_{p,m}(-p) = 0$, because
the top-degree term $\pm \det(Y)^p$ of $\det(I - Y)^p$ contributes $\prod_i [X_i^{\mathbf J}] \det(X_i)^p = 0$. By the valuation bounds and
$p \ge 5$, $p^k a_{m,k} \equiv 0 \pmod{p^{m+3}}$ for $k \ge 4$, and $v_p(p\, a_{m,1}) = mp - 1 \ge m + 3$. Lemma~\ref{lem:three-cycles} with $h = m + 3$ gives
$J_{p,m}(-2p) \equiv -4p^3 a_{m,3} \pmod{p^{m+3}}$, and by \eqref{eq:R-from-J} and Wilson's theorem
\begin{equation}\label{eq:R-from-A}
  R_m \equiv 4 p^2 (-1)^m \alpha_m \pmod{p^3}, \qquad \alpha_m = a_{m,3}/p^{m-1} \in \Z.
\end{equation}
Apply Lemma~\ref{lem:orbit-sums} to the routings with three cycles. Those with trivial stabiliser contribute a multiple of $p^m$ to $a_{m,3}$.
Every other one has a line $\ell = \langle g \rangle \le G$ as its stabiliser, so these are exactly the routings with three cycles fixed by $\ell$,
and their number is divisible by $p^{m-1}$. Hence $\alpha_m$ is, modulo $p$, the sum over the lines $\ell$ of these numbers divided by $p^{m-1}$.

\emph{Fixed routings and voltages.} Let first all coordinates of $g$ be nonzero. Replace the label $x$ of the vertex $(i, x)$ by $x/g_i$; then the
generator of $\ell$ rotates every block by $x \mapsto x + 1$. Label an arc $(i, x) \to (i + 1, y)$ by the difference $y - x \in \mathbb F_p$. The rotation
preserves the labels, so a routing fixed by $\ell$ is determined by its local bijections at the vertices $(i, 0)$, each of which is a
permutation of $\mathbb F_p$, from the labels of the incoming arcs to the labels of the outgoing arcs. Thus the fixed routings correspond to the
$m$-tuples of permutations of $\mathbb F_p$, that is, to the routings of the \emph{quotient}, the digraph with one vertex per block and $p$ arcs, labelled
by $\mathbb F_p$, from each block to the next. The \emph{voltage} of a cycle of the quotient routing is the sum of the labels of its arcs.
Following a cycle of voltage $v$ once around, starting at $(i, x)$, leads back to $(i, x + v)$. Hence a quotient cycle lifts to a single cycle
of the routing if $v \ne 0$, and to $p$ cycles if $v = 0$. Since $p > 3$, the fixed routings with three cycles are those whose quotient routing
has three cycles, all of nonzero voltage.

A cycle of the quotient passes every section the same number of times. For three cycles of sizes $k + l + h = p$, mark them and record in
every section the three sets of labels they use. Given these sets, the quotient routings are obtained by choosing, at every block, a
bijection between the incoming and the outgoing labels of each cycle, and each cycle is a single cycle for $(k-1)!$ of the $k!$ choices at
the last block (and likewise for $l$, $h$). With $w_{klh} = (k-1)!(l-1)!(h-1)!$ and $n_{klh} = \binom p{k,l,h}$, the common number of fixed routings
with three cycles for the lines without zero coordinates is therefore
\[
  \Omega_m = \frac16 \sum_{k+l+h=p} (k!\, l!\, h!)^{m-1} w_{klh}\, F_m(k, l, h),
\]
where $F_m(k, l, h)$ counts the $m$-tuples of marked partitions of $\mathbb F_p$ into parts of sizes $k, l, h$ whose three total voltages are
nonzero; the factor $\frac16$ removes the marking.

\emph{Lines with zero coordinates.} If $g$ has two adjacent zero coordinates, no routing is fixed, by the argument for the stabilisers.
Let $g$ have $z \ge 1$ zero coordinates, all isolated. At a vertex $(i, x)$ with $g_i = 0$ an equivariant local bijection sends the arc from
$(i - 1, y)$ to the arc to $(i + 1, (g_{i+1}/g_{i-1}) y + b_x)$, with a free translation $b_x \in \mathbb F_p$ for each of the $p$ vertices of the block.
After contracting these blocks, the arcs through a contracted block carry the free voltages $b_x$. Each of three quotient cycles of
sizes $k + l + h = p$ uses at least one of them in every contracted block, and the three conditions of nonzero voltage involve disjoint
sets of the $zp$ free variables, so exactly $p^{zp-3}(p-1)^3$ choices are admissible. Counting the remaining choices as above, the number of
fixed routings with three cycles is $\frac16 (p-1)^3 p^{zp-3} (p!)^{m-z} \sum_{k+l+h=p} \frac1{klh}$, of valuation at least $m + z(p - 1) - 3 > m - 1$. These lines
do not contribute. There are $(p-1)^{m-1}$ lines without zero coordinates, hence
$\alpha_m \equiv (p-1)^{m-1}\, \Omega_m/p^{m-1} \equiv (-1)^{m-1}\, \Omega_m/p^{m-1} \pmod p$.

\emph{Counting the voltages.} Fix $k + l + h = p$, let $v = v_{klh}$ and $u = u_{klh}$ be the values of Lemma~\ref{lem:affine-counts}
on and off the line $\mathcal L = \mathcal L_{klh}$, put $n = n_{klh}$ and $\Pi = p(v - u) = n - p^2 u$. The three total voltages of an
$m$-tuple of marked partitions are the coordinates of the sum of their block sums. Hence the number of $m$-tuples with total
$\sigma \in \mathbb F_p^2$ is the $m$-fold convolution $\mathcal P^{*m}(\sigma)$ of $\mathcal P = u + (v - u)\, \mathbf 1_{\mathcal L}$. As $\mathbf 1_{\mathcal L} * \mathbf 1_{\mathcal L} = p\, \mathbf 1_{\mathcal L}$ and
every convolution with a constant function is constant, $\mathcal P^{*m} = (\Pi^m/p)\, \mathbf 1_{\mathcal L} + (n^m - \Pi^m)/p^2$, the constant being fixed
by the total mass $n^m$. All three voltages are nonzero at $p - 1$ points of $\mathcal L$ and at $(p - 1)(p - 2)$ points of the plane, so
\[
  F_m(k, l, h) = \frac{p-1}{p^2} \bigl( (p - 2)\, n^m + 2\, \Pi^m \bigr).
\]
With $n = p\, c_{klh}$ for the unit $c_{klh} = (p-1)!/(k!\, l!\, h!)$ and $\Pi = n - p^2 u$, expanding binomially gives
$F_m(k, l, h)/p^{m-1} \equiv -c_{klh}^m + 2m\, c_{klh}^{m-1} u_{klh} \pmod p$, and with Wilson's theorem
\[
  \alpha_m \equiv \frac S6 + \frac{m \varphi}3 = m \alpha_1 + (1 - m) \frac S6 \pmod p, \qquad S = \sum_{k+l+h=p} \frac1{klh}, \quad \varphi = \sum_{k+l+h=p} w_{klh}\, u_{klh}.
\]
Finally $d \equiv p^2 W_p \equiv \frac23 p^2 S \pmod{p^3}$ by Lemmas~\ref{lem:dimension} and~\ref{lem:harmonic}. Inserting $\alpha_m$ into \eqref{eq:R-from-A} and using $R_1 \equiv -4p^2 \alpha_1$ gives the claim.
\end{proof}

\subsection{Two auxiliary congruences}\label{subsec:auxiliary}

The single trace needs a congruence for the coefficients of a group determinant modulo $p^3$, and both propositions use congruences
for harmonic sums. Let $\Z[y] = \Z[y_d : d \in \mathbb F_p]$, $f = \sum_d y_d X^d \in \Z[y][C_p]$ and $a = \sum_d y_d$. Let
$\operatorname{circ}(y) = \sum_d y_d P^d$ with the cyclic permutation matrix $P$; its determinant is the group determinant $\prod_k f(\zeta^k)$, with
$\zeta$ a primitive complex $p$-th root of unity. Write $f^p = \sum_e h_e X^e$. For an exponent vector $\nu$ with $|\nu| = p$ put
$v(\nu) = \sum_d d\, \nu_d \in \mathbb F_p$; then $h_e = \sum_{|\nu| = p,\ v(\nu) = e} \frac{p!}{\nu!} y^\nu$, and $\eta_e = h_e/p$ is integral for $e \ne 0$.

\begin{lemma}\label{lem:group-determinant}
Let $p \ge 5$. In $\Z[y]$,
\[
  \det \operatorname{circ}(y) \equiv h_0 \pmod{p^2}, \qquad a^p \det \operatorname{circ}(y) \equiv a^p h_0 - \frac12 \sum_{e \ne 0} h_e h_{-e} \pmod{p^3}.
\]
Here $\frac12 \sum_{e \ne 0} h_e h_{-e} \in \Z[y]$, since the terms for $e$ and $-e \ne e$ agree.
\end{lemma}

\begin{proof}
Put $D = \det \operatorname{circ}(y)$. The map $g \mapsto \operatorname{circ}(g)$, $X \mapsto P$, is a ring homomorphism, so $D^p = \det \operatorname{circ}(f^p) = \det(h_0 I + p\, C)$ with
$C = \operatorname{circ}(\eta)$, $\eta = \sum_{e \ne 0} \eta_e X^e$, a circulant matrix with zero diagonal. Modulo $p^4$, the identity contributes $h_0^p$,
and the transpositions contribute $-p^2 h_0^{p-2} \sum_{i < j} C_{ij} C_{ji} = -\frac{p^3}2 h_0^{p-2} \sum_{e \ne 0} \eta_e \eta_{-e}$, since
$\operatorname{Tr} C^2 = p \sum_e \eta_e \eta_{-e}$. The $3$-cycles contribute $p^3 h_0^{p-3}$ times a sum on which the translations of $\mathbb F_p$ act freely
with invariant terms, as $C$ is circulant and $p > 3$; by Lemma~\ref{lem:orbit-sums} this sum vanishes modulo $p$. All other permutations
move at least four points. Hence
\[
  D^p \equiv h_0^p - \frac{p^3}2\, h_0^{p-2} \sum_{e \ne 0} \eta_e \eta_{-e} \pmod{p^4}.
\]
Modulo $p$, $f^p \equiv a^p$, so $h_0 \equiv a^p$ and $D^p \equiv a^{p^2}$; as the Frobenius map of $\mathbb F_p[y]$ is injective,
$D = h_0 + p\delta$ with $\delta \in \Z[y]$. Since $(h_0 + p\delta)^p \equiv h_0^p + p^2 h_0^{p-1}\delta - \frac{p^3}2 h_0^{p-2}\delta^2 \pmod{p^4}$,
comparison gives
\[
  h_0^{p-1} \delta \equiv \frac p2\, h_0^{p-2} \Bigl(\delta^2 - \sum_{e \ne 0} \eta_e \eta_{-e}\Bigr) \pmod{p^2}.
\]
As $h_0 \equiv a^p$ is not a zero divisor modulo $p$, first $\delta \equiv 0 \pmod p$, which is the first congruence, and then $\delta = p\delta'$ with
$h_0 \delta' \equiv -\frac12 \sum_{e \ne 0} \eta_e \eta_{-e} \pmod p$. Multiplying $D = h_0 + p^2 \delta'$ by $a^p \equiv h_0 \pmod p$ gives the
second congruence, because $p^2 \eta_e \eta_{-e} = h_e h_{-e}$.
\end{proof}

\begin{lemma}\label{lem:harmonic}
For $p \ge 5$, $S = \sum_{k + l + h = p} \frac1{klh}$ over positive $k, l, h$ satisfies $S \equiv -2 B_{p-3} \pmod p$, and hence $W_p \equiv \frac23 S \pmod p$.
\end{lemma}

\begin{proof}
The first congruence is \cite[Corollary~4.2]{Zhao}; the second follows with \eqref{eq:glaisher}.
\end{proof}

\subsection{The single trace}\label{subsec:single-trace}

\begin{proposition}\label{prop:single-trace}
For every prime $p \ge 5$, $R_1 = \operatorname{Tr}_E N \equiv \frac12 \dim E \pmod{p^3}$.
\end{proposition}

The proof reduces the single trace to a sum over $2 \times 2$ tables, which is evaluated in Section~\ref{subsec:table-sum}.

\begin{proof}
By \eqref{eq:R-from-A} with $m = 1$, $R_1/p^2 \equiv -4 a_{1,3} \pmod p$, and by the description of the fixed routings in the proof of
Proposition~\ref{prop:pure-recursion}, for $m = 1$, $a_{1,3}$ is congruent modulo $p$ to the number of permutations of $\mathbb F_p$ with three cycles
none of which has sum zero. A permutation with three cycles is an unlabelled partition into three blocks together with
$w_k = (k_1 - 1)!\, (k_2 - 1)!\, (k_3 - 1)!$ cyclic orders, and an ordered partition counts each unlabelled one $6$ times. By Lemma~\ref{lem:affine-counts},
the ordered partitions with block sizes $k$ and three nonzero block sums number
$(p - 1)\, v_k + (p - 1)(p - 3)\, u_k \equiv 2 v_k + 3/B_k \pmod p$: the $p - 1$ points $t\,(k_1, k_2)$, $t \ne 0$, of $\mathcal L_k$ and $(p - 1)(p - 3)$ further
points of the plane have three nonzero coordinates. Here $v_k$ counts the partitions into three zero-sum blocks. With $w_k/B_k = 1/(k_1 k_2 k_3)$ this gives
\begin{equation}\label{eq:R1-v}
  R_1/p^2 \equiv -\frac43 \sum_k w_k v_k - 2S \pmod p.
\end{equation}

It remains to find $v_k$ modulo $p$. Fix block sizes $(k, l, m)$, write $\mathcal P$, $v$, $u$ for the quantities of Lemma~\ref{lem:affine-counts},
$w = (k-1)!\, (l-1)!\, (m-1)!$, $g = -l/m$, and let $\Pi_{klm} = [x^k y^l z^m] \prod_{b \in \mathbb F_p} (x + y\zeta^b + z\zeta^{gb})$ be the coefficient of the
group determinant of $x + yX + zX^g$. Expanding the product over the ordered partitions with block sizes $k, l, m$ gives
$\Pi_{klm} = \sum_s \mathcal P(s)\, \zeta^{s_2 + g s_3}$. On the line the exponent is $t(l + gm) = 0$, and the sum of $\zeta^{s_2 + g s_3}$ over the whole plane
vanishes; hence $\Pi_{klm} = p\,(v - u) = n_{klm} - p^2 u$ by Lemma~\ref{lem:affine-counts}. Take the coefficient of
$x^{k+p} y^l z^m$ in the second congruence of Lemma~\ref{lem:group-determinant} for $x + yX + zX^g$. The term $x^p$ of $a^p$ gives $\Pi_{klm}$ on the
left and $n_{klm}$ on the right (the exponent vector of $x^k y^l z^m$ has $v = l + gm = 0$), the terms $y^p$ and $z^p$ give nothing as $l, m < p$, and
the other terms of $a^p$ have coefficients divisible by $p$, so by the first congruence they contribute equally to both sides modulo $p^3$.
With $h_e h_{-e} = p^2 \eta_e \eta_{-e}$ this gives
\[
  u \equiv \frac12 [x^{k+p} y^l z^m] \sum_{e \ne 0} \eta_e \eta_{-e} \pmod p, \qquad v \equiv \frac{n_{klm}}p + u \equiv \frac{(p-1)!}{k!\, l!\, m!} + u \pmod p.
\]
With $s = l + m$, the two factors of the augmented monomial are
$(p - r, a, c)$ and $(k + r, l - a, m - c)$ with $c = r - a$ and $1 \le r < s$, and $e \ne 0$ means $sa \not\equiv lr$. By Wilson's theorem
\[
  w \cdot \frac{(p-1)!}{(p-r)!\, a!\, c!} \cdot \frac{(p-1)!}{(k+r)!\, (l-a)!\, (m-c)!} \equiv -\frac{1}{l\, m\, r\, (s-r)} \cdot \frac{\binom la \binom mc}{\binom sr},
\]
and summing over $a$ by Vandermonde, except for the residue $a \equiv lr/s$,
\[
  w\, u \equiv \frac1{2lm} \sum_{r=1}^{s-1} \frac{h(s, l, r) - 1}{r(s - r)},
\]
where $h(s, l, r) = \binom la \binom m{r-a}/\binom sr$ for the least nonnegative residue $a$ of $lr/s$ if $0 \le a \le l$ and $0 \le r - a \le m$, and $h(s, l, r) = 0$
otherwise. Summing, and using $\sum w\,(p-1)!/(k!\, l!\, m!) = (p-1)!\, S \equiv -S$,
\[
  \sum_k w_k v_k \equiv -S + \frac{V_p - U_p}{2} \pmod p
\]
with
\[
  U_p = \sum_{s=2}^{p-1} \sum_{l, r = 1}^{s-1} \frac1{l(s-l) r(s-r)}, \qquad V_p = \sum_{s=2}^{p-1} \sum_{l, r=1}^{s-1} \frac{h(s, l, r)}{l(s-l) r(s-r)}.
\]
Inserting this into \eqref{eq:R1-v} gives $R_1/p^2 \equiv -\frac23 (S + V_p - U_p)$. By Lemmas~\ref{lem:table-sum} and~\ref{lem:harmonic},
$V_p - U_p \equiv 3 B_{p-3} \equiv -\frac32 S$, so $R_1/p^2 \equiv \frac13 S$; and $\frac12 \dim E \equiv \frac12 p^2 W_p \equiv \frac13 p^2 S \pmod{p^3}$ by Lemmas~\ref{lem:dimension}
and~\ref{lem:harmonic}.
\end{proof}

\subsection{The table sum}\label{subsec:table-sum}

For a table $A = \begin{psmallmatrix} a & b \\ c & d \end{psmallmatrix}$ of nonnegative integers with $a + b + c + d = s$, row sums $l = a + b$, $m = c + d$, column sums
$r = a + c$, $t = b + d$, all positive, and $\Delta = ad - bc$, put
\[
  W(A) = \frac{(l-1)!\, (m-1)!\, (r-1)!\, (t-1)!}{s!\, a!\, b!\, c!\, d!} = \frac1{lmrt} \cdot \frac{\binom la \binom mc}{\binom sr}, \qquad \Phi_{p-1}(s) = \sum_A W(A)\, \Delta^{p-1} .
\]
For fixed $s, l, r$ the hypergeometric weights sum to $1$, and $\Delta = sa - lr$; so for $s < p$ the sum of all $W(A)$ is the summand of $U_p$
and the sum over the tables with $\Delta \equiv 0 \pmod p$ is the summand of $V_p$. By Fermat, $1 - \Delta^{p-1}$ is the indicator of $\Delta \equiv 0$, hence
\begin{equation}\label{eq:VU-Phi}
  V_p - U_p \equiv -\sum_{s=1}^{p-1} \Phi_{p-1}(s) \pmod p .
\end{equation}

\begin{lemma}\label{lem:table-sum}
For $p \ge 5$, $\sum_{s=1}^{p-1} \Phi_{p-1}(s) \equiv -3 B_{p-3} \pmod p$. Consequently $V_p - U_p \equiv 3 B_{p-3} \pmod p$.
\end{lemma}

\begin{proof}
Let $I$ be the linear functional on polynomials in $v$ with $I(v^n) = 1/(n+1)$, the integral over $[0, 1]$. It is $p$-integral on polynomials
of degree at most $p - 2$, and below it is applied only to such polynomials.

\emph{Fixed row sums.} Fix $l$ and $m = s - l$; then $\Delta = am - lc$. Since $(r-1)!\, (t-1)!/s! = I(v^{r-1} (1-v)^{t-1})/s$,
\[
  \sum_{a, c} W(A)\, \Delta^{p-1} = \frac{I(D)}{slm}, \qquad D = \sum_{0 < a + c < s} \binom la \binom mc \Delta^{p-1} v^{a+c-1} (1-v)^{s-a-c-1},
\]
and as the tables with $a + c \in \{0, s\}$ have $\Delta = 0$, $v(1-v)\, D = (p-1)!\, [z^{p-1}]\, (1 - v + ve^{mz})^l (1 - v + ve^{-lz})^m$.

\emph{Expansion.} Let $L(v, z) = \log(1 - v + ve^z) = \sum_{n \ge 1} \kappa_n(v) z^n/n!$. Then $\kappa_1 = v$ and $\kappa_{n+1} = v(1-v) \kappa_n'$, so $\kappa_n \in \Z[v]$
vanishes at $v = 0, 1$ for $n \ge 2$, and $I(\kappa_n) = B_n$ for $n \ge 2$, since $\int_0^1 L(v, z)\, dv = z + z/(e^z - 1) - 1$. With $s = l + m$,
\[
  l L(v, mz) + m L(v, -lz) = slm\, G, \qquad G = \sum_{n \ge 2} \kappa_n q_n \frac{z^n}{n!}, \qquad q_n = \frac{m^{n-1} + (-1)^n l^{n-1}}s,
\]
where $q_n$ is an integral homogeneous polynomial in $l, m$ of degree $n - 2$. Expanding $\exp(slm\, G)$ by the number $j$ of factors $G$ gives
\[
  \frac{I(D)}{slm} = \sum_{j \ge 1} (slm)^{j-1} P_j, \qquad P_j = (p-1)!\, I\Bigl( [z^{p-1}]\, \frac{G^j}{j!\, v(1-v)} \Bigr),
\]
with $P_j$ homogeneous of degree $p - 1 - 2j$ in $l, m$. Only $1 \le j \le (p-1)/2$ occur, and as $\deg \kappa_n \le n$, the argument of $I$ has degree at most
$p - 3$ in $v$, so $P_j$ is $p$-integral. Summing over the triangle $T$ of pairs $l, m \ge 1$ with $s = l + m \le p - 1$ gives
$\sum_{s=1}^{p-1} \Phi_{p-1}(s)$.

\emph{One factor.} As $\kappa_{p-1}/(v(1-v)) = \kappa_{p-2}'$, $P_1 = q_{p-1} (\kappa_{p-2}(1) - \kappa_{p-2}(0)) = 0$.

\emph{Two factors.} For $a, b \ge 2$ with $a + b = p - 1$, repeated integration by parts, using $\kappa_{n+1} = v(1-v) \kappa_n'$ and the vanishing at the
ends, gives $I(\kappa_a \kappa_b/(v(1-v))) = (-1)^a I(\kappa_{p-3}) = (-1)^a B_{p-3}$. Hence $P_2 = \frac12 B_{p-3} \sum_{a=2}^{p-3} (-1)^a \binom{p-1}a q_a q_{p-1-a}$.
The formula for $q_n$ also gives $q_0 = 1/(lm)$ and $q_1 = 0$, and $(slm)^2 q_a q_b = (l m^a + m(-l)^a)(l m^b + m(-l)^b)$ for all $a, b \ge 0$.
Hence the alternating binomial sum over all $0 \le a \le p - 1$ is $2 s^{p-3}/(lm)$; the terms $a = 1, p - 2$ vanish
since $q_1 = 0$, and $a = 0, p - 1$ give $2 q_{p-1}/(lm)$. Therefore $slm\, P_2 = B_{p-3} (s^{p-2} - l^{p-2} - m^{p-2})$. By Fermat,
$\sum_T s^{p-2} = \sum_s (s - 1) s^{p-2} \equiv -1$ and $\sum_T l^{p-2} = \sum_l (p - 1 - l)\, l^{p-2} \equiv 1$, so two factors contribute $-3 B_{p-3}$.

\emph{At least three factors.} For $j \ge 3$ the contribution is $\sum_{s=1}^{p-1} s^{j-1} g(s)$ with $g(s) = \sum_{l=1}^{s-1} F(l, s - l)$, where $F = (lm)^{j-1} P_j$ is
homogeneous of degree $p - 3$. The summation formula $\sum_{l=0}^{s-1} f(l) = \sum_{i \ge 0} \frac{B_i}{i!} \bigl(f^{(i-1)}(s) - f^{(i-1)}(0)\bigr)$, with $f^{(-1)}(x) = \int_0^x f$
and $B_1 = -\frac12$, applied to $f(x) = F(x, s - x)$ shows that $g$ is a polynomial in $s$ with $p$-integral coefficients (only $i \le p - 2$ occur), whose $i$-th term is
homogeneous of degree $p - 2 - i$. Since $s^{j-1} g$ has degree less than $2(p-1)$ and no constant term, $\sum_s s^{j-1} g(s) \equiv -[s^{p-j}]\, g$, which
comes from $i = j - 2$. This term vanishes, because $f$ vanishes to order $j - 1$ at $x = 0$ and at $x = s$.

Together, $\sum_{s=1}^{p-1} \Phi_{p-1}(s) \equiv -3 B_{p-3}$, and \eqref{eq:VU-Phi} gives the second statement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pure}]
Insert Proposition~\ref{prop:single-trace} into Proposition~\ref{prop:pure-recursion}: $(1 - m)d - m\frac d2 = (1 - \frac{3m}2) d$.
\end{proof}
\section{Traces of mixed words}\label{sec:word-equality}

\begin{theorem}\label{thm:word-equality}
Let $p \ge 5$. For every word $w$ in $N$ and $T$,
\[
  \operatorname{Tr}_E\bigl((N - T)\, w(N, T)\bigr) \equiv 0 \pmod{p^3}.
\]
Consequently every word of length $m$ in $N$ and $T$ has the same trace as $N^m$ modulo $p^3$; in particular
$\operatorname{Tr}_E(M^2) = \operatorname{Tr}_E(TNTN) \equiv \operatorname{Tr}_E(N^4) \pmod{p^3}$.
\end{theorem}

Equivalently, $N - T$ lies in the radical of the trace pairing modulo $p^3$ on the algebra generated by $N$ and $T$; the theorem does not
say that $N$ and $T$ commute or agree modulo $p^3$. The proof lifts a congruence for one polynomial source to all words, by inclusion and exclusion over $(0,1)$-matrices and an orbit count.

\subsection{The source}\label{subsec:source}

Put $\Delta = \Theta - \sigma(\Theta)$; by \eqref{eq:permutation-invariance}, $\rho(P)\, \Delta = \Delta\, \rho(P) = \Delta$ for every permutation matrix $P$. Define the
integral polynomial
\[
  \Xi(K) = [Y^{\mathbf J}] \bigl( \det(I + KY)^{2p} - \det(K + Y)^{2p} \bigr)
\]
in the entries of a $p \times p$ matrix $K$. Since $\operatorname{Tr}_{\mathcal F} \rho(ZK) = [t^{p^2}] \det(I + tZK)^{2p}$, extraction gives
$\operatorname{Tr}(\Theta \rho(K)) = [Y^{\mathbf J}] \det(I + KY)^{2p}$, and by \eqref{eq:particle-hole}, cyclicity, transposition and the symmetry of $\Theta$,
$\operatorname{Tr}(\sigma(\Theta) \rho(K)) = [Y^{\mathbf J}] \det(K + Y)^{2p}$. Hence
\begin{equation}\label{eq:source-trace}
  \Xi(K) = \operatorname{Tr}_{\mathcal F}\bigl(\Delta\, \rho(K)\bigr).
\end{equation}

The source $\Xi$ carries the difference of the two operators, and Theorem~\ref{thm:word-equality} follows from two divisibility statements for it.

\begin{proposition}\label{prop:source-content}
For $p \ge 5$, coefficientwise $p^3 \mid \Xi(K)$ and $p^4 \mid \Xi(\operatorname{circ} c)$, where $\operatorname{circ} c$ is the circulant matrix with first
row $(c_0, \dots, c_{p-1})$ in independent variables.
\end{proposition}

The proof is given in Section~\ref{subsec:proof-source-content}.

\subsection{From the source to all words}\label{subsec:word-sources}

To reach a word of length $s + 1$, insert $s$ further factors $\rho(Z_i)$ or their Hodge conjugates. Let $s \ge 1$ and $\eta \in \{0, 1\}^s$. For
independent $p \times p$ matrices $Z_1, \dots, Z_s$ put
\[
  L_\eta(Z_1, \dots, Z_s) = \operatorname{Tr}_{\mathcal F}\Bigl(\Delta \prod_{i=1}^s \sigma^{\eta_i}\bigl(\rho(Z_i)\bigr)\Bigr),
\]
an integral polynomial, homogeneous of degree $p^2$ in each $Z_i$. Its coefficient of $Z_1^{\mathbf J} \cdots Z_s^{\mathbf J}$ is the trace of a word, and the
divisibility of $\Xi$ passes to it.

\begin{lemma}\label{lem:word-source-content}
Coefficientwise $p^3 \mid L_\eta$ and $p^4 \mid L_\eta(\operatorname{circ} c_1, \dots, \operatorname{circ} c_s)$.
\end{lemma}

\begin{proof}
For invertible $Z_i$, \eqref{eq:particle-hole}, \eqref{eq:source-trace} and the multiplicativity of $\rho$ give
\[
  L_\eta = \Bigl(\prod_{\eta_i = 1} \det(Z_i)^{2p}\Bigr)\, \Xi\Bigl(\prod_i Z_i^{[\eta_i]}\Bigr), \qquad Z^{[0]} = Z, \quad Z^{[1]} = Z^{-\mathsf T}.
\]
Substitute $Z_i^{-\mathsf T} = \operatorname{adj}(Z_i)^{\mathsf T}/\det Z_i$ and multiply by a large power of $\prod_i \det Z_i$. The right-hand side becomes
an integral polynomial divisible by $p^3$ by Proposition~\ref{prop:source-content}, and the left-hand side is a product of determinants
times $L_\eta$. The $p$-content of a nonzero integral polynomial, the largest power of $p$ dividing all its coefficients, is multiplicative
by Gauss's lemma, since polynomial rings over $\mathbb F_p$ have no zero divisors. Each determinant has $p$-content $1$, so the $p$-content of $L_\eta$
is that of the right-hand side, and $p^3 \mid L_\eta$. Products, transposes and inverses of circulants are
circulants, so the same argument with the second statement of Proposition~\ref{prop:source-content} and $\det(\operatorname{circ} c) \equiv (\sum_j c_j)^p
\not\equiv 0 \pmod p$ gives the second claim, including singular circulants.
\end{proof}

The $p$-content $p^3$ alone would lose a factor $p$ for every extracted matrix. The coefficient is therefore written, by inclusion and
exclusion, as a signed sum of values at $(0,1)$-matrices, on which a group of order $p^{s+1}$ acts; each orbit supplies the missing factors.

\begin{proposition}\label{prop:orbit-count}
$p^{s+4}$ divides $[Z_1^{\mathbf J} \cdots Z_s^{\mathbf J}]\, L_\eta$.
\end{proposition}

\begin{proof}
For a polynomial $F$ of total degree at most $n$ in $n$ variables, the coefficient of the product of all variables is
$\sum_U (-1)^{n - |U|} F(\mathbf 1_U)$, summed over the sets $U$ of variables, where $\mathbf 1_U$ is the $(0,1)$-vector with support $U$: a monomial
contributes $\sum_{U \supseteq \operatorname{supp}} (-1)^{n - |U|}$, which vanishes unless its support consists of all variables, and then it is their
product. Applied to $L_\eta$, of total degree $s p^2$ in its $s p^2$ variables,
\[
  [Z_1^{\mathbf J} \cdots Z_s^{\mathbf J}]\, L_\eta = \sum_{Z_1, \dots, Z_s} (-1)^{s p^2 - |Z|}\, L_\eta(Z_1, \dots, Z_s),
\]
summed over the $s$-tuples of $(0,1)$-matrices, with $|Z|$ the total number of entries $1$. For $D_n$ itself this is Stones's formula
\cite[Theorem~3]{Stones12}. Let $P$ be a cyclic permutation matrix. The group $G = \mathbb F_p^{s+1}$ acts on the tuples by
$Z_i \mapsto P^{a_{i-1}} Z_i P^{-a_i}$, which preserves $|Z|$, and every summand is invariant: the inner powers of $P$ cancel in the product, also at conjugated
factors because $\sigma(\rho(P)) = \rho(P)$, and the outer ones are absorbed by the invariance of $\Delta$ under $\rho(P)$. The same holds for independent
permutation matrices at the $s + 1$ positions.

Let $A \le G$ be the stabiliser of a tuple. If $A$ contains a nonzero vector with a zero coordinate, it has two adjacent coordinates
$a_{i-1}, a_i$ of which exactly one is zero, so $Z_i$ is fixed by a cyclic shift of its rows or of its columns alone. Then all its rows or
all its columns are equal, $Z_i$ has rank at most one, $\operatorname{rank}(Z_i \otimes I_{2p}) \le 2p < p^2$, and $\rho(Z_i) = \sigma(\rho(Z_i)) = 0$: the summand vanishes. If $\dim A \ge 2$, some
coordinate projection has a nontrivial kernel, and the same applies. Hence a nonvanishing summand has either a trivial stabiliser, and an
orbit of length $p^{s+1}$ on which every value has valuation at least $3$ by Lemma~\ref{lem:word-source-content}; or a stabiliser
spanned by a vector $a$ with all coordinates nonzero. In the second case choose permutation matrices $S_i$ with $S_i^{-1} P^{a_i} S_i = P$;
then $C_i = S_{i-1}^{-1} Z_i S_i$ satisfies $P C_i P^{-1} = C_i$, so it is a circulant $(0,1)$-matrix, and $L_\eta(Z) = L_\eta(C)$ has valuation at least $4$ by
Lemma~\ref{lem:word-source-content}, on an orbit of length $p^s$. By Lemma~\ref{lem:orbit-sums} the two cases give:
\begin{center}
\small
\begin{tabular}{lccc}
\toprule
stabiliser & orbit length & valuation of each summand & valuation of the orbit\\
\midrule
trivial & $p^{s+1}$ & $\ge 3$ & $\ge s + 4$\\
line without zero coordinates & $p^s$ & $\ge 4$ (circulants) & $\ge s + 4$\\
\bottomrule
\end{tabular}
\end{center}
This proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:word-equality}]
Extracting the coefficient in the definition of $L_\eta$ and using Lemma~\ref{lem:fock},
\[
  [Z_1^{\mathbf J} \cdots Z_s^{\mathbf J}]\, L_\eta = \operatorname{Tr}\Bigl(\Delta \prod_{i=1}^s \sigma^{\eta_i}(\Theta)\Bigr) = (p!)^{s+1} \operatorname{Tr}_E\bigl((N - T)\, W_\eta(N, T)\bigr),
\]
where $W_\eta$ has $N$ in the $i$-th place if $\eta_i = 0$ and $T$ if $\eta_i = 1$. Since $v_p(p!) = 1$, Proposition~\ref{prop:orbit-count} gives the
congruence for every nonempty word; for the empty word $\operatorname{Tr} N = \operatorname{Tr} T$ holds exactly, because $T$ is conjugate to $N$. For words
$U$, $V$ it follows that $\operatorname{Tr}(UTV) - \operatorname{Tr}(UNV) = -\operatorname{Tr}((N - T) VU) \equiv 0 \pmod{p^3}$, so every $T$ in a word can be replaced by $N$
without changing the trace modulo $p^3$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:source-content}}\label{subsec:proof-source-content}

The first statement comes from counting routings of a two-block graph, as in Section~\ref{sec:pure-traces}. For the second, the
coefficients on circulants are $p$-th powers modulo $p$, their $p$-th roots are given by a sum over partitions of $\mathbb F_p$ into three
parts, and this sum is invariant under inversion in the group ring. Write $\Xi = A - B$ with $A(K) = [Y^{\mathbf J}] \det(I + KY)^{2p}$ and
$B(K) = [Y^{\mathbf J}] \det(K + Y)^{2p}$. Exactly
\begin{equation}\label{eq:B-from-A}
  B(K) = \det(K)^{2p} A(K^{-1}).
\end{equation}
Both are invariant under independent permutations of the rows and of the columns of $K$, and every exponent matrix $M$ of $K$ that
occurs has all row and column sums equal to $p$.

\paragraph{Routings.} For such an $M$ let $G_M$ be the directed graph on two blocks of vertices $u_1, \dots, u_p$ and $v_1, \dots, v_p$
with $M_{ij}$ marked parallel arcs $u_i \to v_j$ and one arc $v_j \to u_k$ for all $j, k$. Every vertex has in- and out-degree $p$. A
\emph{routing} chooses at every vertex a bijection from the incoming to the outgoing arcs; the resulting successor permutation of the
arcs splits into cycles. Let $a_k(M)$ be the number of routings with exactly $k$ cycles and $M! = \prod_{i,j} M_{ij}!$.

\begin{lemma}\label{lem:routings}
For every $M$, $b_k(M) = a_k(M)/M!$ is an integer, $v_p(b_1(M)) \ge p - 2$, and
\[
  [K^M]\, A \equiv 4 p^3\, b_3(M) \pmod{p^4}.
\]
In particular $p^3 \mid A$, and by \eqref{eq:B-from-A} and Gauss's lemma, applied as in the proof of Lemma~\ref{lem:word-source-content}, $p^3 \mid B$ and $p^3 \mid \Xi$.
\end{lemma}

\begin{proof}
Giving every arc its own variable and expanding $\det(I - X)^{-t} = \exp(t \sum_{\ell \ge 1} \operatorname{Tr} X^\ell/\ell)$ (see \cite[(3.5)]{FoataZeilberger}) identifies the multilinear
coefficient with the routings, with a factor $t$ per cycle; merging the parallel variables gives
$B_M(t) := [K^M Z^{\mathbf J}] \det(I - KZ)^{-t} = \sum_k b_k(M)\, t^k$. The group $\prod_{i,j} S_{M_{ij}}$ of permutations of parallel arcs acts freely
on the routings: an element fixing a routing fixes every arc $v_j \to u_k$, every cycle contains such an arc, and a permutation of
the arcs of a cycle that preserves the successor map and fixes one arc is the identity. Hence $b_k(M)$ is an integer. Since the
$K$-degree $p^2$ is odd, $[K^M] A = -B_M(-2p)$.

The graph is Eulerian, and its adjacency matrix has characteristic polynomial $\lambda^{2p-2}(\lambda^2 - p^2)$, because the product of
the two transition matrices is $M \mathbf J = p \mathbf J$. By the matrix-tree theorem \cite[Theorem~7]{BEST} every vertex is the root of $p^{2p-2}$ spanning
arborescences, and by the BEST theorem \cite[Theorem~6]{BEST} $a_1(M) = p^{2p-2} ((p-1)!)^{2p}$. As $M_{ij} \le p$ and at most $p$ entries equal $p$,
$v_p(M!) \le p$ and $v_p(b_1) \ge p - 2$.

Finally $B_M(-p) = 0$: the coefficient of $Z^{\mathbf J}$ in $\det(I - KZ)^p$ comes from the top-degree part $(-1)^{p^2} \det(K)^p \det(Z)^p$,
and $[Z^{\mathbf J}] \det(Z)^p = 0$ for odd $p$, since exchanging two rows fixes the monomial and negates $\det(Z)^p$. Since the $b_k$ are
integers and $v_p(p\, b_1) \ge p - 1 \ge 4$, Lemma~\ref{lem:three-cycles} with $h = 4$ gives $[K^M] A = -B_M(-2p) \equiv 4p^3 b_3 \pmod{p^4}$.
\end{proof}

\paragraph{Frobenius roots on circulants.} Let $P$ be the cyclic permutation matrix and $\operatorname{circ} c = \sum_d c_d P^d$, so that
$(\operatorname{circ} c)_{ij} = c_{j-i}$. By Lemma~\ref{lem:routings}, $A/p^3$ and $\Xi/p^3$ are integral polynomials. The simultaneous rotation
$K \mapsto P K P^{-1}$ permutes their exponent matrices, preserves their coefficients, and does not change the monomial that an exponent matrix
gives at $\operatorname{circ} c$. By Lemma~\ref{lem:orbit-sums}, modulo $p$ only the
rotation-fixed exponent matrices remain. These are the circulant ones $M(m)$, $M(m)_{i, i+d} = m_d$ with $\sum_d m_d = p$, and their monomial
is $(c^m)^p$. Hence
\[
  (A/p^3)(\operatorname{circ} c) \equiv h(c)^p, \qquad (\Xi/p^3)(\operatorname{circ} c) \equiv q(c)^p \pmod p,
\]
for the forms $h(c) = \sum_m \bigl([K^{M(m)}] A/p^3\bigr)\, c^m$ and $q(c) = \sum_m \bigl([K^{M(m)}] \Xi/p^3\bigr)\, c^m$ in $\mathbb F_p[c_0, \dots, c_{p-1}]$, homogeneous of
degree $p$. Both are invariant under the affine substitutions $c_d \mapsto c_{ad + b}$, $a \ne 0$, which come from row and column permutations.
Identify $c$ with $\sum_d c_d P^d$ in the group ring $\mathbb F_p[C_p]$, with convolution powers $c^k$, and put $\omega(c) = \sum_d c_d$. Since
$\det(\operatorname{circ} c) \equiv \omega(c)^p$, \eqref{eq:B-from-A} gives, as an identity in the localisation at $\omega$,
\begin{equation}\label{eq:q-from-h}
  q(c) = h(c) - \omega(c)^{2p}\, h(c^{-1}).
\end{equation}

\paragraph{The three-cycle form.} For a nonempty proper subset $S \subset \mathbb F_p$ with $k = |S|$ and $s = \sum_{i \in S} i$ put
$f_c(S) = \omega(c)^k - [P^{-s}]\, c^k$, and let
\[
  \Psi(c) = \sum_{\{S_1, S_2, S_3\}} \prod_{j=1}^3 (|S_j| - 1)!\, f_c(S_j),
\]
the sum over the partitions of $\mathbb F_p$ into three nonempty unlabelled parts.

\begin{lemma}\label{lem:three-cycle-form}
$q(c) = 4 \bigl( \Psi(c) - \omega(c)^{2p}\, \Psi(c^{-1}) \bigr)$.
\end{lemma}

\begin{proof}
The coefficient of $c^m$ in $h$ is $[K^M] A/p^3 \bmod p$ with $M = M(m)$. If $m$ is not
$p$ times a unit vector, all $m_d < p$ and $M! = \prod_d (m_d!)^p \equiv \prod_d m_d!$ is a unit, and by Lemma~\ref{lem:routings} this coefficient is
$4 a_3(M)/M! \bmod p$. The rotation of both blocks acts on the routings with three cycles, so by Lemma~\ref{lem:orbit-sums} modulo $p$ only the fixed routings count;
mark the parallel arcs so that the rotation preserves the marks. A fixed routing is determined by its two local bijections at one
representative of each block. In the quotient the $p$ arcs $V \to U$ carry labels $i \in \mathbb F_p$, one local bijection assigns to each
label an arc of colour $d$ (weight $c_d$), and the other a permutation of the labels; a cycle $S$ of this permutation has the voltage
$\sum_{i \in S}(i + d_i)$. A quotient cycle with nonzero voltage lifts to one cycle, one with voltage zero to $p$ cycles; since $3 < p$, the fixed
routings with three cycles are those with three quotient cycles of nonzero voltage. The weighted number of colourings of a support $S$
with nonzero voltage is $f_c(S)$, there are $(|S| - 1)!$ cyclic orders on $S$, and the $\prod_d m_d!$ assignments of the marked parallel arcs
cancel against $M!$. Hence $h$ and $4 \Psi$ have the same coefficients at all monomials other than the pure ones $c_d^p$, and $h - 4\Psi$ is a linear
combination of the $c_d^p$. Both $h$ and $\Psi$ are invariant under the cyclic shifts of the labels (for $\Psi$, $f_{P^a c}(S) = f_c(S + a)$ and translations permute the partitions, so $\Psi(P^a c) = \Psi(c)$), so
these coefficients are equal and $h - 4\Psi$ is a multiple of $\sum_d c_d^p = \omega(c)^p$. This multiple cancels in \eqref{eq:q-from-h}, since
$\omega(c^{-1}) = \omega(c)^{-1}$.
\end{proof}

\begin{lemma}\label{lem:inversion}
For every $c \in \mathbb F_p[C_p]$ with $\omega(c) = 1$, $\Psi(c) = \Psi(c^{-1})$.
\end{lemma}

\begin{proof}
All computations are in $\mathbb F_p$. Since $(P - 1)^p = 0$, the truncated series $\log$ and $\exp$ are inverse bijections between
$1 + I$ and $I$ for the augmentation ideal $I$; in particular every $c$ with $\omega(c) = 1$ is a unit, $c^{-1} = \exp(-\log c)$. With $\lambda = \log P$ one has $\mathbb F_p[C_p] = \mathbb F_p[\lambda]/(\lambda^p)$. As in the proof of
Lemma~\ref{lem:three-cycle-form}, $\Psi(P^a c) = \Psi(c)$. For $c$ with $\omega(c) = 1$ write $\log c = \sum_{j=1}^{p-1} d_j \lambda^j$; then
$c' = P^{-d_1} c = \exp(z)$ with $z = \sum_{j \ge 2} d_j \lambda^j$, and $(c')^{-1} = P^{d_1} c^{-1}$. It therefore suffices to show that $\Psi(\exp z)$ is an even
polynomial in independent variables $d_2, \dots, d_{p-1}$, since inversion replaces $z$ by $-z$.

\emph{Step 1.} For every $a$ in the group ring, $[P^0]\, a = \omega(a) + [\lambda^{p-1}]\, a$: on $P^i = \exp(i\lambda)$ the coefficient
$[\lambda^{p-1}] \exp(i\lambda) = i^{p-1}/(p-1)!$ is $-1$ for $i \ne 0$ and $0$ for $i = 0$. Hence, for $c = \exp z$,
\[
  f_c(S) = -[\lambda^{p-1}] \exp\bigl(|S|\, z + s(S)\, \lambda\bigr).
\]

\emph{Step 2.} The value $f_c(S)$ depends only on $|S|$ and $s(S)$; write $f_c(k, s)$. Let $k = (k_1, k_2, k_3)$ be positive with
$\sum_i k_i = p$, and $\mathcal P_k$ as in Lemma~\ref{lem:affine-counts}. The ordered partitions with block sizes $k$ contribute
$\sum_s \mathcal P_k(s) F_k(s)$ with $F_k(s) = \prod_i f_c(k_i, s_i)$ and $s_3 = -s_1 - s_2$. The unweighted sum of $F_k$ over the plane is
$2\omega(c)^p$ for every $c$: in the expansion of the product, the term without brackets gives $p^2 \omega(c)^p$,
each term with one bracket $-p\, \omega(c)^p$, each term with two brackets $\omega(c)^p$, and the term with three brackets
$-[P^0]\, c^p$, which is $-\omega(c)^p$ because $c^p = \omega(c)^p$ in $\mathbb F_p[C_p]$. Since
$\mathcal P_k = u_k + (v_k - u_k)\, \mathbf 1_{\mathcal L_k}$ and $\prod_i (k_i - 1)! \cdot (v_k - u_k) = -1/(k_1 k_2 k_3)$ by Lemma~\ref{lem:affine-counts}, summing over the ordered
$k$ gives
\[
  6\, \Psi(c) = 2 \kappa\, \omega(c)^p - \Lambda(c), \qquad \Lambda(c) = \sum_k \frac1{k_1 k_2 k_3} \sum_{t \in \mathbb F_p} \prod_{i=1}^3 f_c(k_i, t k_i),
\]
with the constant $\kappa = \sum_k \prod_i (k_i - 1)! \cdot u_k$.
The unknown values $u_k$ only enter through $\kappa$, so $\Psi(\exp z)$ is even exactly when $\Lambda(\exp z)$ is.

\emph{Step 3.} By Step~1, $f_c(k_i, t k_i) = -[\lambda^{p-1}] \exp\bigl(k_i (z + t\lambda)\bigr)$ for $c = \exp z$. Expanding the exponential, part $i$ contributes,
for $n_i$ factors of $z$ of total weight $w_i$ (with $\operatorname{wt}(d_j) = j$) and $\ell_i = p - 1 - w_i$, the term
$-k_i^{n_i} (t k_i)^{\ell_i}\, [\lambda^{w_i}] z^{n_i} / (n_i!\, \ell_i!)$. Put $n = \sum n_i$, $W = \sum w_i$ and $L = \sum \ell_i = 3(p-1) - W$. The sum over $t$
is $\sum_t t^L$, which is $-1$ if $L$ is a positive multiple of $p - 1$ and $0$ otherwise. The weight $W = 0$ occurs only for $n = 0$, the
constant term, and $W = 3(p-1)$ gives $L = 0$. Hence the part of $\Psi(\exp z) = \frac\kappa3 - \frac16 \Lambda(\exp z)$ of positive degree is
\[
  -\frac16 \sum_{\substack{k_i > 0 \\ k_1 + k_2 + k_3 = p}} \prod_{i=1}^3 \frac{k_i^{e_i}}{n_i!\, \ell_i!}\, [\lambda^{w_i}] z^{n_i}, \qquad e_i = n_i + \ell_i - 1 \ge 0,
\]
summed over the insertions with $W \in \{p - 1, 2(p-1)\}$.

\emph{Step 4.} Let $T(e) = \sum_{k_i > 0,\, \sum k_i = p} \prod_i k_i^{e_i}$. If $n$ is odd, $\sum_i e_i = n + L - 3$ is even; the triples of nonzero residues with
sum zero have representatives of sum $p$ or $2p$, exchanged by negation, so $2T(e) = \sum \prod_i x_i^{e_i}$ over $x_i \in \mathbb F_p^\times$ with
$x_1 + x_2 + x_3 = 0$. Scaling shows that this vanishes unless $\sum_i e_i \equiv 0 \pmod{p-1}$, that is $n \equiv 3 \pmod{p-1}$. Since $2n \le W \le 2(p-1)$,
the only odd degree left is $n = 3$. For $0 \le e_i \le p - 1$ the plane sum $\sum_{x, y \in \mathbb F_p} x^{e_1} y^{e_2} (-x-y)^{e_3}$ vanishes if $\sum_i e_i = p - 1$ and
equals $e_1!\, e_2!\, e_3!$ if $\sum_i e_i = 2(p-1)$, where only $x^{p-1} y^{p-1}$ survives; if all $e_i > 0$ and $\sum_i e_i$ is even, it is $2T(e)$.

\emph{Step 5.} Polarise the cubic part by $z = t_1 \lambda^i + t_2 \lambda^j + t_3 \lambda^k$ with $2 \le i, j, k \le p - 1$, not necessarily distinct, and take the coefficient of $t_1 t_2 t_3$,
summing over the $27$ assignments of the three insertions to the three parts; since $6$ is invertible in $\mathbb F_p$, these coefficients
determine the cubic part. The weight is $i + j + k \in \{p - 1, 2(p-1)\}$.

If $i + j + k = p - 1$, every assignment has $0 < e_r \le p - 1$ and $\sum e_r = 2(p-1)$. The plane sum gives $T(e) = \frac12 \prod_r e_r!$, so the
coefficient is a common factor times $\sum \prod_r e_r!/\ell_r!$. A part with one insertion contributes $e_r!/\ell_r! = 1$, an empty part
$(p-2)!/(p-1)! = -1$, a pair of weight $w$ in one part $(\ell_r + 1) = -w$, and three insertions in one part $2$:
\begin{center}
\small
\begin{tabular}{lcc}
\toprule
distribution of the three insertions & assignments & contribution\\
\midrule
all in one part & $3$ & $2 \cdot (-1)^2 = 2$ each\\
a pair of weight $w$, a single one, an empty part & $6$ for each pair & $(-w) \cdot 1 \cdot (-1) = w$ each\\
all in different parts & $6$ & $1$ each\\
\bottomrule
\end{tabular}
\end{center}
The sum is $6 + 6\bigl((i + j) + (i + k) + (j + k)\bigr) + 6 = 6 + 12(p - 1) + 6 = 12p \equiv 0$.

If $i + j + k = 2(p-1)$ and no insertion has weight $p - 1$, no two insertions fit into one part, all $e_r = \ell_r > 0$ with $\sum e_r = p - 1$, and the
plane sum vanishes. Otherwise exactly one insertion has weight $p - 1$ and the two others have weights $i + j = p - 1$. Using
$1/(i!\, j!) = -(-1)^i$ and $(p-1)! = -1$, the quotient $T(e)/\prod_r \ell_r!$ is $-\frac12$ for the first and $\frac12$ for the second of the two
remaining types, which gives the contributions $-\frac16 \cdot (-\frac12)$ and $-\frac16 \cdot \frac12$ per assignment ($e$ and $\ell$ up to order):
\begin{center}
\small
\begin{tabular}{lccccc}
\toprule
distribution & $e$ & $\ell$ & $2T(e)$ & assignments & each\\
\midrule
all in different parts & $(0, j, i)$ & $(0, j, i)$ & $(-1)^i$ & $6$ & $\frac1{12}$\\
smaller two together & $(0, 1, p-2)$ & $(0, 0, p-1)$ & $-1$ & $6$ & $-\frac1{12}$\\
\bottomrule
\end{tabular}
\end{center}
Here $2T(0, j, i) = -\sum_{x \ne 0} x^j (-x)^i = (-1)^i$. The two types cancel. Hence the cubic
part vanishes, and $\Psi(\exp z)$ is even.
\end{proof}

\begin{lemma}\label{lem:affine-determination}
Let $p$ be odd and $f \in \mathbb F_p[x_i : i \in \mathbb F_p]$ homogeneous of degree $p$ and invariant under $x_i \mapsto x_{ai + b}$, $a \ne 0$. If $f$
vanishes at all points of $\mathbb F_p^p$ with $\sum_i x_i = 1$, then $f = 0$.
\end{lemma}

\begin{proof}
Put $x_0 = 1 - \sum_{i \ne 0} x_i$. A polynomial of total degree at most $p$ in $x_1, \dots, x_{p-1}$ that vanishes on $\mathbb F_p^{p-1}$ is a linear
combination of the $x_i^p - x_i$ with constant coefficients: division by these monic polynomials leaves a remainder of degree less
than $p$ in each variable, which is determined by its values, and the quotients are constants by the degree. Homogenising,
$f = L^p - L\, \omega^{p-1}$ with $L = \sum_i a_i x_i$ and $\omega = \sum_i x_i$, where $a$ is unique up to adding a constant vector. Invariance under
translations forces $a_i = a_0 + t i$, and a multiplier $i \mapsto \lambda i$ with $\lambda \ne 1$ forces $t = 0$; then $L = a_0 \omega$ and $f = 0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:source-content}]
The first statement is Lemma~\ref{lem:routings}. By Lemmas~\ref{lem:three-cycle-form} and~\ref{lem:inversion}, $q$ vanishes at every point with $\omega(c) = 1$, so
by Lemma~\ref{lem:affine-determination} $q = 0$ as a polynomial, and $(\Xi/p^3)(\operatorname{circ} c) \equiv 0 \pmod p$ coefficientwise.
\end{proof}
\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof-main}

Let $p \ge 5$. By Theorem~\ref{thm:word-equality} and Theorem~\ref{thm:pure} with $m = 4$,
\[
  \operatorname{Tr}_E(M^2) = \operatorname{Tr}_E(TNTN) \equiv \operatorname{Tr}_E(N^4) \equiv -5 \dim E \pmod{p^3},
\]
and $\dim E \equiv p^2 W_p \pmod{p^3}$ by Lemma~\ref{lem:dimension}; in particular $p^2 \mid \operatorname{Tr}_E(M^2)$. Since $(p!)^4 = p^4 ((p-1)!)^4 \equiv p^4 \pmod{p^5}$ by
Wilson's theorem, \eqref{eq:digit-trace} gives
\[
  D_{2p} = -(p!)^4 \operatorname{Tr}_E(M^2) \equiv 5\, p^6\, W_p \pmod{p^7},
\]
which is the first statement of Theorem~\ref{thm:main}. For $p \ge 7$ the factor $5$ is a unit modulo $p$, so if $p \nmid W_p$, that is, if $p$ is not
a Wolstenholme prime, then $v_p(D_{2p}) = 6$; in particular $D_{2p} \ne 0$.
\qed

For $p = 5$ the congruence gives $5^7 \mid D_{10}$ and does not establish nonvanishing; the conjecture at order $10$ is known by Glynn's
theorem \cite[Theorem~3.2]{Glynn}.
\section{Concluding remarks}\label{sec:rem}

\paragraph{The trace algebra.} By Theorems~\ref{thm:pure} and~\ref{thm:word-equality}, every word of length $m$ in $N$ and $T$ has
the trace $(-1)^m (1 - \frac{3m}2)\, d$ modulo $p^3$, with $d = \dim E$. These trace identities have the following algebraic interpretation.

\begin{corollary}\label{cor:dual}
Let $p \ge 5$, let $\mathcal B$ be the unital $\Z_p$-algebra generated by $N$ and $T$, and put $\lambda(A) = \operatorname{Tr}_E(A)/p^2 \bmod p$ for $A \in \mathcal B$.
If $p \nmid W_p$, the radical $\mathfrak R = \{A \in \mathcal B : \lambda(AB) = 0 \text{ for all } B \in \mathcal B\}$ is the two-sided ideal generated by $p$,
$N - T$ and $(N + I)^2$, and
\[
  \mathcal B/\mathfrak R \cong \mathbb F_p[\varepsilon]/(\varepsilon^2), \qquad N, T \mapsto -1 + \varepsilon, \qquad \lambda(1) = W_p, \quad \lambda(\varepsilon) = \tfrac32 W_p .
\]
If $p \mid W_p$, then $\lambda = 0$ on $\mathcal B$.
\end{corollary}

\begin{proof}
Every word trace, including $\operatorname{Tr} I = d \equiv p^2 W_p \pmod{p^3}$, is divisible by $p^2$, so $\lambda$ is well defined, and since $\lambda(AB) = \lambda(BA)$,
$\mathfrak R$ is a two-sided ideal. It contains $p$, it contains $N - T$ by Theorem~\ref{thm:word-equality}, and it contains $(N + I)^2$: for a word $w$ of length
$m$ the trace of $(N + I)^2 w$ is congruent to
$(-1)^m d \bigl( (1 - \frac{3(m+2)}2) - 2 (1 - \frac{3(m+1)}2) + (1 - \frac{3m}2) \bigr) = 0$ modulo $p^3$. Modulo the ideal $J$ generated by
these three elements, $\mathcal B$ is spanned over $\mathbb F_p$ by $1$ and $\varepsilon = N + I$, with $\varepsilon^2 = 0$, and $\lambda$ has on them the Gram
matrix $W_p \begin{psmallmatrix} 1 & 3/2 \\ 3/2 & 0 \end{psmallmatrix}$ of determinant $-\frac94 W_p^2$. If $p \nmid W_p$, this form is nondegenerate, so $1$ and
$\varepsilon$ are independent modulo $\mathfrak R$, and $\mathfrak R = J$. If $p \mid W_p$, every word trace is divisible by $p^3$.
\end{proof}

In particular $\operatorname{Tr}_E f(N) \equiv d\, f(-1) + \frac32 d\, f'(-1) \pmod{p^3}$ for every integral polynomial $f$, and
$D_{2p}/p^6 \equiv 5 \dim E/p^2 \pmod p$: the residue is determined by a dimension rather than by spectral data. In the trace computations the
one- and two-cycle terms are eliminated, and the first remaining term, the three-cycle coefficient, gives $S \equiv -2 B_{p-3}$, the quantity in
Wolstenholme's congruence (Lemma~\ref{lem:harmonic}).

\paragraph{Finite multiple zeta values.} In the ring $\mathcal A = \prod_p \mathbb F_p / \bigoplus_p \mathbb F_p$ of \cite[Section~7]{Kaneko},
Theorem~\ref{thm:main} says that $(D_{2p}/p^6 \bmod p)_p = -20\, Z_{\mathcal A}(3)$ with $Z_{\mathcal A}(3) = (B_{p-3}/3 \bmod p)_p$ \cite[Example~7.4]{Kaneko}, while
$(W_p \bmod p)_p = -4\, Z_{\mathcal A}(3)$. Bachmann's theorem is the statement $Z_{\mathcal A}(3) \ne 0$. Under the conjecture of Kaneko and Zagier
\cite[Conjecture~9.5 and Example~9.4]{Kaneko}, $Z_{\mathcal A}(3)$ corresponds to the class of $\zeta(3)$ modulo $\zeta(2)$.

\paragraph{Wolstenholme primes.} At a Wolstenholme prime the argument gives only $v_p(D_{2p}) \ge 7$. For both known ones the order $2p$ is
not covered by the results of Drisko and Glynn for $q \pm 1$ with $q$ prime, since $2p - 1$ and $2p + 1$ are composite. There the product formula
in the proof of Lemma~\ref{lem:dimension} gives $\dim E/p^3 \equiv W_p/p$, so the next residue is
$D_{2p}/p^7 \equiv 5 W_p/p - \tau_p \pmod p$, where
$\tau_p = (\operatorname{Tr}_E(M^2) + 5 \dim E)/p^3$ is not determined by the methods of this paper: besides the next term of $\dim E$ it
contains contributions of free orbits of the rotation groups. With the normalisation of Section~\ref{subsec:compression}, a computation gives
$(\operatorname{Tr}_E(NT) - \operatorname{Tr}_E(N^2))/p^3 \equiv 5 \pmod 7$ at $p = 7$, which rules out a uniform extension of
Theorem~\ref{thm:word-equality} modulo $p^4$. Determining $\tau_p$ requires additional information about the next digit of the mixed traces.
\section{Formalisation}\label{sec:lean}

Theorem~\ref{thm:main}, the orders $122$, $302$ and $326$ of Corollary~\ref{cor:orders}, and Corollary~\ref{cor:dual} are formalised in Lean~4 with
Mathlib, both at release v4.34.0, and checked by the Lean kernel. The formal statements use the coefficient $D_n$ of Section~\ref{sec:introduction}
and the difference $L_n^e - L_n^o$, linked by a formal proof of Janssen's identity. The formal proof covers Sections~\ref{sec:digit}
to~\ref{sec:proof-main}, including Wolstenholme's theorem, the congruence~\eqref{eq:glaisher} and Lemma~\ref{lem:harmonic}, which are cited in the text.
Corollary~\ref{cor:dual} is formalised for the ring generated by $N$ and $T$ over $\Z$; it has the same quotient $\mathcal B/\mathfrak R$, since
$p \in \mathfrak R$. The range $p < 10^{11}$ in Corollary~\ref{cor:orders} rests on \cite{BHMT}. The sources are in the repository
\url{https://github.com/totallyunknown/alon-tarsi-2p} (tag \texttt{alon-tarsi-2p-v1}) and are checked with \texttt{lake build}.

\section*{Use of AI}
AI tools (Claude by Anthropic and Codex by OpenAI) were used in the course of this research to explore mathematical
ideas, develop and check proofs, implement and test computations, and prepare the manuscript. The author critically
reviewed the mathematical arguments and references, cross-checked them with the Lean formalisation described in Section~\ref{sec:lean} and by
computation (the traces in Section~\ref{sec:digit} for $n \le 6$ and the numerical values in Corollary~\ref{cor:orders} and Section~\ref{sec:rem}), and
takes full responsibility for the content.

{\small\raggedright

}
\end{document}